\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype,xcolor,tikz,hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!60!black,
 pdftitle={A sharp bound on the entanglement advantage for two-mode boson bunching in a Fourier circuit},
 pdfauthor={Yair Lavi}}
\newcommand{\SupplementDOI}{10.5281/zenodo.25300389}
\newcommand{\C}{\mathbb C}
\newcommand{\per}{\operatorname{per}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\Ropt}{R_U^{*}}
\newcommand{\Rfix}{R_{U,\eta}}
\newcommand{\pr}{p_{\mathrm{id}}}
\newcommand{\HH}{\mathrm H}
\newcommand{\VV}{\mathrm V}

\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cW}{\mathcal W}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Ucal}{\mathcal U}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\olog}{O_{\log}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{A sharp bound on the entanglement advantage\\for two-mode boson bunching in a Fourier circuit}
\author{Yair Lavi}
\date{19 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that, in a family of Fourier optical circuits, the optimal
two-mode bunching probability over arbitrary internal states is less than
$8/(3\sqrt{3})$ times the optimum over fully separable internal states.
One photon enters each input of a $q$-mode Fourier transform and each of
$h$ auxiliary inputs. A beam splitter of intensity transmittance $\eta$
mixes Fourier output 0 with an equal superposition of the auxiliary modes.
Success means that all $q+h$ photons emerge through one selected splitter
output and Fourier output 1, in any distribution. The bound holds for all
$q\ge2$, $h\ge1$, and $0\le\eta<1$, and is sharp: it is approached at
$\eta=1/2$ as $q=3h\to\infty$. We determine the unrestricted optimum
exactly and give attaining states using two internal levels. Enhancement
is measured relative to identical photons at the same device setting.
Optimizing the splitter and photon allocation yields exponential
enhancement for both classes, with base $1.176278\ldots$ per photon.
For fixed $h$, the ratio of their separately optimized enhancements minus
one is asymptotic to $(\log q)^{-2}$.
\end{abstract}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}

\section{The device and the comparisons}\label{sec:model}

Boson bunching concerns events in which photons occupy the same output
mode or, more generally, a prescribed subset of output modes. Here we
study two-mode bunching: all incident photons emerge through two designated
outputs, in any distribution between them. For bunching into a single
output mode, identical photons maximize the probability \cite{ShchOpt}.
With several retained outputs, however, suitable internal-state
preparations can exceed that benchmark \cite{SNC}.

Two resources enter this comparison: choosing different internal states,
such as polarizations, at different input ports, and entangling those
states across ports. The first already permits enhancement over identical
photons. Our question is how much additional advantage entanglement
provides in a Fourier interferometer. We compare arbitrary internal
states with fully separable states, meaning mixtures of independent
preparations, both at a common device setting and when each class retunes
the device to maximize its enhancement over identical photons.

Let $q\ge2$ and $h\ge1$ be integers, $n=q+h$, and put
$\omega=\exp(2\pi i/q)$. Label the Fourier inputs by
$Q=\{0,\ldots,q-1\}$ and the auxiliary inputs by a disjoint set $A$
of size $h$. Write $I=Q\cup A$. There is one photon per input.
The Fourier matrix has entries $\omega^{ab}/\sqrt q$ in row $a$,
column $b$. Mix output 0 with the equal superposition of the auxiliary
modes, obtained as row 0 of an $h$-mode Fourier matrix. For beam-splitter
intensity transmittance $0\le\eta<1$, the columns of the two retained rows are
\begin{equation}\label{eq:device}
 w_a=q^{-1/2}(\sqrt\eta,\omega^a)^T\quad(a\in Q),\qquad
 w_b=\sqrt{(1-\eta)/h}\,(1,0)^T\quad(b\in A).
\end{equation}
The two-mode bunching event, which we call success, occurs when all $n$
photons occupy these two retained outputs,
in any distribution, with internal states unresolved.
The rows are orthonormal since $\sum_{a\in Q}\omega^a=0$.
The optical transformation acts as the identity on internal states.
Figure~\ref{fig:device} shows the circuit; $F_q$ and $F_h$ denote the
Fourier transformations on the two groups of modes.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,>=stealth]
\path[use as bounding box] (0,0) rectangle (154,67);
\node[font=\footnotesize] at (24,65) {One photon per input};
\node[anchor=west,inner sep=0pt] at (0,52) {$q$ inputs};
\node[anchor=west,inner sep=0pt] at (0,14) {$h$ inputs};
\draw[->] (16,52) -- (24,52);
\draw[->] (16,14) -- (24,14);
\draw (24,42) rectangle (40,62);
\node at (32,52) {$F_q$};
\draw (24,4) rectangle (40,24);
\node at (32,14) {$F_h$};
\draw[->] (40,51) -- (75,51) -- (82,44) -- (90,44);
\node[anchor=south] at (55,52) {output 0};
\draw[->] (40,20) -- (75,20) -- (82,27) -- (90,27);
\node[anchor=north] at (56,19) {output 0};
\draw (90,24) rectangle (108,48);
\node[align=center] at (99,36) {beam\\splitter\\$\eta$};
\draw[->,blue!60!black,line width=0.8pt] (40,58) -- (132,58);
\node[anchor=south,text=blue!60!black] at (82,59) {Fourier output 1};
\draw[blue!60!black,fill=blue!4] (132,54) rectangle (154,62);
\node[text=blue!60!black] at (143,58) {retained};
\draw[->,blue!60!black,line width=0.8pt] (108,44) -- (132,44);
\draw[blue!60!black,fill=blue!4] (132,40) rectangle (154,48);
\node[text=blue!60!black] at (143,44) {retained};
\draw[->] (108,28) -- (130,28);
\node[anchor=west] at (132,28) {vacuum};
\draw[->] (40,44) -- (55,44);
\node[anchor=north west,align=left] at (57,44) {other outputs:\\vacuum};
\draw[->] (40,8) -- (55,8);
\node[anchor=west] at (57,8) {other outputs: vacuum};
\end{tikzpicture}
\caption{Optical circuit for $q$ Fourier inputs and $h$ auxiliary inputs. Success
requires all $q+h$ photons in the two highlighted outputs, in any
distribution, and vacuum in every unretained output. The groups of $q-2$ other
Fourier outputs and $h-1$ other auxiliary outputs are absent when their counts
are zero. Detection does not resolve internal states.}
\label{fig:device}
\end{figure}

For an internal Hilbert space $\cH$, a unit vector
$\psi\in\cH^{\otimes n}$ specifies the internal state, with factors
indexed by the occupied input ports. A pure product is
$u_1\otimes\cdots\otimes u_n$, with each $u_i$ unit. A fully separable
state is a convex mixture of pure products. An identical-photon input
has the form $u^{\otimes n}$. The spatial transformation acts identically
on all internal labels, and the detectors do not resolve those labels.
Let $p_\eta(\psi)$ be the success probability and let $\pr(\eta)$ be
its value on an identical-photon input. Write $p_U(\eta)$ and
$p_P(\eta)$ for the suprema over arbitrary and fully separable internal
states, respectively, allowing every internal dimension. The subscripts
$U$ and $P$ stand for unrestricted and product. By linearity, the two
suprema may be taken over pure internal states and pure products, respectively.

Define the \emph{enhancement} relative to identical photons at the same
setting, and the two comparisons between preparation classes, by
\begin{align}
 R_\eta(\psi)&=p_\eta(\psi)/\pr(\eta),&
 R_{X,\eta}&=p_X(\eta)/\pr(\eta),&
 R_X^*&=\sup_{0\le\eta<1}R_{X,\eta}\quad(X=U,P),\label{eq:definitions}\\
 G_\eta&=\frac{p_U(\eta)}{p_P(\eta)}
       =\frac{R_{U,\eta}}{R_{P,\eta}},&&
 G^*=\frac{R_U^*}{R_P^*}.\label{eq:gains}
\end{align}
The counts $(q,h)$ are common to the two classes throughout these
definitions. Thus $G_\eta$ compares the best probabilities in one device,
whereas $G^*$ lets each class retune the splitter to maximize its
enhancement. Neither definition optimizes the absolute probability over
the splitter. At $\eta=1$ an auxiliary photon cannot reach either retained
output, so both success probabilities vanish and enhancement is undefined.
We use natural logarithms, and $a_n\sim b_n$ means $a_n/b_n\to1$.

\section{Results and context}\label{sec:intro}

\begin{theorem}[Finite entanglement advantage]\label{th:finite}
For all integers $q\ge2$, $h\ge1$ and all $0\le\eta<1$,
\[
 1\le G_\eta<\frac8{3\sqrt3},\qquad
 1\le G^*<\frac8{3\sqrt3}.
\]
Moreover $G_\eta>1$ exactly when $R_{U,\eta}>1$, and
\begin{equation}\label{eq:advantage-threshold}
 G^*>1\quad\Longleftrightarrow\quad R_U^*>1
       \quad\Longleftrightarrow\quad q\ge4.
\end{equation}
The constant for the first comparison is sharp:
$G_{1/2}\to8/(3\sqrt3)$ when $q=3h$ and $h\to\infty$.
At each setting an explicitly given pure product with two internal levels
attains strictly more than $3\sqrt3/8$ of the unrestricted optimum.
\end{theorem}

The constructive bound is proved in Section~\ref{sec:separable} and
Appendix~\ref{app:finite}. Sharpness requires an upper bound on
\emph{every} product input, proved in Appendix~\ref{app:gaussian}.
The finite product optimum itself is not determined here.

Theorem~\ref{th:opt} gives the exact unrestricted enhancement as the maximum
of at most $q+1$ explicit expressions, both for a fixed splitter setting
and after optimizing that setting. It also constructs maximizing states
using only two internal levels. This finite reduction underlies the
comparison and asymptotic results below.

\begin{theorem}[Fixed auxiliary count]\label{th:fixedh}
For each fixed integer $h\ge1$, as $q\to\infty$,
\begin{align*}
 R_U^*\sim R_P^*&\sim\frac1{h!}\left(\frac q{e\log q}\right)^h,\\
 G^*-1&\sim\frac1{(\log q)^2},&
 R_U^*-R_P^*&\sim\frac{q^h}{e^h h!(\log q)^{h+2}}.
\end{align*}
At either class's maximizing setting $\eta_X$ ($X=U,P$),
$G_{\eta_X}-1\sim1/(\log q)^2$ and
$R_{U,\eta_X}-R_{P,\eta_X}\sim q^h/[e^h h!(\log q)^{h+2}]$.
For large $q$ such settings exist.
These are statements at optimizing settings, not uniform statements in
$\eta$.
\end{theorem}

Convergence of the leading enhancement equivalent can be slow: for
$h=1$ and $q=10^6$, numerical evaluation of the exact candidate formula
\eqref{eq:joint} gives $R_U^*/[q/(e\log q)]\approx0.8362$.

For proportional counts both classes instead have exponential growth.
Let $\alpha_0$ be the unique solution in $(0,1)$ of
\[
 \alpha_0^{\alpha_0/(1-\alpha_0)}=\frac1{2-\alpha_0},
 \qquad \alpha_0\approx0.3090922613.
\]
Theorem~\ref{th:allocation} proves that, at fixed total photon count
$n=q+h$, both classes favor $h/n\to\alpha_0$, and
\[
 \max_{q+h=n}R_X^*\sim K_X n^{-(1-\alpha_0)/2}L_0^n,
 \quad L_0=(2-\alpha_0)^{\alpha_0}\approx1.1762783383,
 \quad X=U,P,
\]
with explicit positive constants $K_U,K_P$. At these
enhancement-maximizing configurations, the unrestricted and separable
success probabilities are nevertheless asymptotic to positive constants
times $\sqrt n e^{-n}$; see Section~\ref{sec:absolute}.
Theorem~\ref{th:proportional} gives the asymptotics for each proportional
split, while Theorem~\ref{th:retuned} maximizes the ratio with separate
retuning at a common split. Table~\ref{tab:comparisons} distinguishes
these comparisons.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{0.59\linewidth}cl@{}}
\toprule
Comparison & Ratio & Reference\\
\midrule
Common setting, supremum over $q,h,\eta$
 & $\approx1.5396$ & Theorem~\ref{th:finite}\\
Each class retunes; maximize ratio over common splits
 & $\approx1.5385$ & Theorem~\ref{th:retuned}\\
Each class independently optimizes splitter and split
 & $\approx1.5094$ & Theorem~\ref{th:allocation}\\
Each class retunes; common $h/q=1/2$
 & $\approx1.4874$ & Section~\ref{sec:absolute}\\
\bottomrule
\end{tabular}
\caption{Ratios of unrestricted to separable enhancement. The first
value is the exact supremum $8/(3\sqrt3)$ over finite devices; the
remaining values are limits as the total photon count tends to infinity.}
\label{tab:comparisons}
\end{table}
These values are multiplicative ratios; subtracting one gives the relative
gain. Maximizing the ratio over a common split differs from taking the
ratio of the two independently optimized enhancements.

\subsection{Relation to earlier work}

For an $n\times n$ matrix $H$, its Schur power $\Pi(H)$ is the
$n!\times n!$ matrix indexed by permutations $\sigma,\tau$, with entries
\[
 \Pi(H)_{\sigma,\tau}=\prod_{i=1}^{n}H_{\sigma(i),\tau(i)}.
\]
The permanent-on-top conjecture, proposed by Soules in 1966 \cite{Soules},
asserted that the largest eigenvalue of $\Pi(H)$ equals the permanent of
$H$ for every complex positive semidefinite matrix $H$. In the optical
setting, $H_{il}=w_i^*w_l$ is the Gram matrix of the retained-output
amplitudes, and its order $n$ is the photon count. Shchesnovich showed that
the optimal enhancement over identical photons equals the largest
eigenvalue of $\Pi(H)$ divided by the permanent of $H$
\cite[Eqs.~(6)--(8)]{ShchOpt}; Section~\ref{sec:assign} derives this identity.

Bapat and Sunder proved the conjecture for matrices of order at most
three in 1986 \cite{BS}. Shchesnovich disproved it in general with a
complex $5\times5$, rank-two counterexample in 2016 \cite{ShchPOT}, and
Tran subsequently gave a simpler counterexample \cite{Tran}. The
remaining order-four case was settled by the author
\cite[Thm.~3.1]{Lavi}, using a computer-assisted proof with exact
certificates. Thus five is the smallest possible counterexample order.
In the present circuit, the explicit $q=4,h=1$ construction of Pioge,
Cerf and Novo (PCN) attains enhancement $7/(3\sqrt5)>1$
\cite[Eq.~(51)]{PCN}, as recovered in
Section~\ref{sec:small-photon-examples}. Together these results show that
five is the minimum photon number for enhancement over identical photons
with one photon per occupied input.

At the enhancement-maximizing setting $\eta=5^{-1/4}$, the identical-photon
and unrestricted success probabilities are approximately $0.06211$ and
$0.06481$, respectively. At $\eta=0$, identical photons attain $3/32=0.09375$.
Corollary~\ref{cor:absolute-probability} gives the absolute-probability
optimum for every fixed $q,h$.

Seron, Novo and Cerf demonstrated enhanced multimode bunching with product
internal states \cite{SNC}. PCN constructed polarization
entangled inputs for a Fourier interferometer followed by a splitter with
one auxiliary photon \cite[Secs.~IV--V]{PCN}. Their enhancement tends to
two, and they asked whether their family is optimal over all internal
states. Zixuan He answered this negatively for odd Fourier sizes $q\ge5$ using
a spin-singlet construction, invariant under a common polarization
rotation \cite{He}; that Zenodo record was removed on 18 December~2026,
and Section~\ref{sec:singlet-identification} derives the construction and
its enhancement formula.
In particular, this construction already attains
the six-photon optimum $3^{1/5}$ displayed in Table~\ref{tab:six}; the
same-setting value in the preceding row is obtained by substituting into
the formula in \cite{He}. Our exact optimization proves these values optimal, includes
even sizes, and identifies the limits of optimality of both earlier
families. At odd sizes He's singlet first loses after joint optimization
at $q=39$, and at its own preferred setting at $q=49$
(Theorem~\ref{th:singlet}).

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lccc@{}}
\toprule
Six-photon preparation & $\eta^5$ & Enhancement & Absolute probability\\
\midrule
PCN, four $\HH$ and two $\VV$ & $1/24$ & $2\cdot24^{-1/5}$
 & $\frac{12}{125}(1-24^{-1/5})24^{-1/5}$\\
He, three of each, same setting & $1/24$ & $4\cdot24^{-2/5}$
 & $\frac{24}{125}(1-24^{-1/5})24^{-2/5}$\\
He, optimized setting & $1/9$ & $3^{1/5}$
 & $\frac{24}{125}(1-9^{-1/5})9^{-2/5}$\\
\bottomrule
\end{tabular}
\caption{One photon at each of five Fourier inputs and one auxiliary input.
Here $\HH,\VV$ are two orthonormal internal states. The preparations are
superpositions of assignments with the indicated occupations. All three
probabilities refer to the same two-output success event.}
\label{tab:six}
\end{table}

The fixed-rank analysis of \cite[Prop.~2.1 and proof of Cor.~6.1]{Rates}
already implies that arbitrary and product inputs with two retained modes
differ by at most a factor $\binom{n+3}{3}$. It therefore implies equality
of their exponential rates. After optimizing the splitter and photon
allocation, both preparation classes in our Fourier circuit have
enhancement base $L_0\approx1.1763$ per photon. This is smaller than the
sharp base $e/2\approx1.3591$ obtainable over all interferometers with
two retained outputs \cite[Thm.~1.1 and Cor.~6.1]{Rates}.
Our constant bound, exact optimum and
finer asymptotics concern the specific Fourier circuit
\eqref{eq:device}. The product-overlap construction from that work is
derived in Section~\ref{sec:overlap}.
Schubr's two-mode Fourier spectrum \cite[Thm.~11.6]{Schubr} supplies the
initial Fourier coefficients at every $q$, including composite sizes;
Appendix~\ref{app:ring} derives them in our normalization.

PCN also considered several photons entering one auxiliary mode and
obtained a family whose optimized enhancement grows approximately as
$0.1303n$ \cite[Sec.~VI, Eq.~(85)]{PCN}. They observed that an additional
interferometer and postselection realize the same enhancement with one
photon per input. Their construction therefore lies within our framework.
The unrestricted optimal enhancement is unchanged when the $h$ auxiliary
inputs and their Fourier transform are replaced by $h$ photons in one
auxiliary mode, both at fixed splitter setting and after optimizing it
(Lemma~\ref{lem:auxiliary}).

Our optimization improves their linearly growing construction to
exponential growth in the same Fourier--beam-splitter stage, allowing
arbitrary internal states. The linear growth describes their particular
family, rather than an upper bound on the unrestricted optimum.

Sections~\ref{sec:formula}--\ref{sec:proof} give the exact solution and
its spectral proof. Section~\ref{sec:separable} gives the product
comparison; Section~\ref{sec:asymptotics} derives the sharp asymptotics.
Section~\ref{sec:one} treats the earlier constructions. All estimates
needed for the arbitrary-dimensional product bound are included in
Appendix~\ref{app:gaussian}.

\section{Exact optimization and maximizing states}\label{sec:formula}

\subsection{A list of at most \texorpdfstring{$q+1$}{q+1} candidates}

Identical photons give enhancement 1. We compare this value with $q$
further candidates, indexed by $j=0,\ldots,q-1$.
Set $B=\binom nq$ and use $0^0=1$. For each $j=0,\ldots,q-1$ put
\[
 d=q-j,\qquad K=\min(d,j+h).
\]
For the candidate indexed by $j$, success places $j$ Fourier photons
and all $h$ auxiliary photons in the retained splitter output, giving
occupation $j+h$. The untouched Fourier output 1 then contains
$d=q-j$ photons. The remaining count $j=q$, $d=0$ contributes only to
the constant candidate, as shown in Proposition~\ref{prop:spec}.

\begin{theorem}[Exact unrestricted enhancement and attaining states]\label{th:opt}
For $0\le j<q$ define $D_j=\max(q-j,j+h)$ and
\begin{align}
 S_j&=\sum_{e=0}^{\min(q-j,j)}
 \frac{\binom{q-j}e\binom je}{\binom{D_j}e\binom{q-1}e},\label{eq:Sj}\\
 C_j&=\binom{j+h}h S_j.\label{eq:R2}
\end{align}
For the device \eqref{eq:device}, the reference probability and the two
optimal ratios are
\begin{align}
 \pr(\eta)&=\frac{q!\,h!}{q^q h^h}(1-\eta)^h(1+B\eta^q), \label{eq:prob}\\
 \Rfix(q,h)&=\max\left\{1,\ \max_{0\le j<q}
              C_j\frac{\eta^j}{1+B\eta^q}\right\},\label{eq:fixed}\\
 \Ropt(q,h)&=\max\left\{1,\ \max_{0\le j<q}
       \frac{q-j}{q}C_j\left(\frac{j}{(q-j)B}\right)^{j/q}\right\}.
       \label{eq:joint}
\end{align}
A winning index $j$ in \eqref{eq:joint} uses $\eta^q=j/[(q-j)B]$.
When $j+h\le d$ this coefficient reduces to
\begin{equation}\label{eq:easy}
 C_j=\binom{j+h}{j}\frac qd .
\end{equation}
Two internal levels suffice at every setting. The amplitudes below
realize each candidate in \eqref{eq:fixed}.
\end{theorem}

The $j=0$ term is redundant in both maxima: $C_0=1$, so its
contribution in \eqref{eq:fixed} never exceeds 1, and its optimized
value in \eqref{eq:joint} equals 1. We retain it for consistent
indexing with the coefficient recurrence.

The optimal absolute probability at a \emph{fixed} setting is
$\pr(\eta)\Rfix(q,h)$. At $\eta=1$ both probabilities vanish, since an
auxiliary photon cannot reach either retained port. At $\eta=0$ the
ratio is at most one, as will also follow from the proof.
Raising the entries in \eqref{eq:joint} to the $q$th power gives
rational numbers, so comparisons require no numerical root finding.

\subsection{The exact threshold for optimized advantage}

\begin{proposition}\label{prop:threshold}
For every $q\ge2$ and $h\ge1$, $R_U^*>1$ if and only if $q\ge4$.
\end{proposition}

\begin{proof}
For $j=1$, \eqref{eq:Sj} gives $S_1=1+1/\max(q-1,h+1)$.
The $q$th power of this candidate in \eqref{eq:joint} is
\begin{equation}\label{eq:threshold-candidate}
 V(q,h)=
 \begin{cases}
 \displaystyle\frac{(h+1)^q}{(q-1)\binom{q+h}q},&h\le q-2,\\[6pt]
 \displaystyle\frac{[(q-1)(h+2)/q]^q}{(q-1)\binom{q+h}q},&h\ge q-2.
 \end{cases}
\end{equation}
Suppose $q\ge4$ and extend these expressions to real $h\ge1$ by
$\binom{q+h}q=\prod_{i=1}^q(h+i)/q!$. In the first range,
\[
 V(q,h)=\frac{q!}{q-1}
 \prod_{i=1}^q\left(1+\frac{i-1}{h+1}\right)^{-1}
\]
increases with $h$. In the second range its logarithmic derivative is
\begin{align*}
 \frac{\partial}{\partial h}\log V(q,h)
 &=\frac1{h+2}\sum_{i=1}^q\frac{i-2}{h+i}\\
 &\ge\frac1{h+2}\left(-\frac1{h+1}+\frac1{h+3}+\frac2{h+4}\right)>0.
\end{align*}
The expression in parentheses equals
$2(h^2+3h-1)/[(h+1)(h+3)(h+4)]>0$.
The two formulas join at $h=q-2$, so
\[
 V(q,h)\ge V(q,1)=\frac{2^q}{q^2-1}>1.
\]
The last inequality starts at $16>15$ and propagates because
$2(q^2-1)>(q+1)^2-1$ for $q\ge4$.

For $q=2$, the sole positive-index candidate has square
$(h+2)/[2(h+1)]<1$. For $q=3$, the candidates $j=1,2$ have cubes
\[
 \frac89\left(1+\frac1{(h+1)(h+3)}\right)\le1,
 \qquad
 \frac23\left(1-\frac1{(h+2)^2}\right)<1,
\]
respectively. The first equals one only at $h=1$.
Together with the constant candidate, these comparisons prove the claim.
\end{proof}

\subsection{Preparing a maximizing state}\label{sec:state}

Choose orthonormal internal states $\HH,\VV$. For a $d$-subset $S$ of
$I$, let $\ket{S}$ assign $\HH$ to the inputs in $S$ and $\VV$ to its
complement. This is occupation $(d,n-d)$ in that order. Define
\[
 a_d(S)=
 \begin{cases}\omega^{\sum_{a\in S}a},& S\subseteq Q,\\
 0,&\text{otherwise},\end{cases}
 \qquad f_k=\binom nk-\binom n{k-1},\qquad \binom n{-1}=0.
\]
For $d$-sets $S,T$ put $e(S,T)=|S\setminus T|$ and form
\begin{equation}\label{eq:state}
 y_S=\frac{f_K}{\binom nK}
     \sum_{|T|=d}\frac{(-1)^{e(S,T)}}{\binom{n-K}{e(S,T)}}
                    \overline{a_d(T)},\qquad
 \psi_j=\sqrt{\frac{B}{f_K C_j}}\,\sum_{|S|=d}y_S\ket{S}.
\end{equation}
Section~\ref{sec:proof} proves $C_j>0$ and
$\sum_S|y_S|^2=f_K C_j/B$. Conjugation in \eqref{eq:state} is for the
positive Fourier exponent in \eqref{eq:device}. Reverse the exponent
and conjugate the amplitudes to use the opposite convention.
For the constant candidate $1$ use $\HH^{\otimes n}$.
In particular this works at $\eta=0$.
For fixed $q,h,j$, the state $\psi_j$ does not depend on $\eta$:
the same state realizes its candidate in \eqref{eq:fixed} at every
setting. The maximizing index $j$ may change with $\eta$.

\subsection{Equivalent auxiliary arrangements}

\begin{lemma}[Equivalence of auxiliary arrangements]\label{lem:auxiliary}
At fixed $q,h,\eta$, the unrestricted optimal enhancement is unchanged
if the $h$ distinct auxiliary inputs and their Fourier transformation
are replaced by $h$ photons in one auxiliary mode. In the latter
arrangement allow arbitrary internal states, including entanglement
with the Fourier inputs. The equality also holds after optimizing $\eta$.
\end{lemma}

\begin{proof}
Let $P_A$ be the orthogonal projection onto the internal tensors symmetric
under all permutations of the auxiliary factors, acting as the identity
on the Fourier factors. Let $J$ be the isometric identification of that
symmetric auxiliary space with the internal state space of $h$ photons
in one spatial mode. Postselecting all auxiliary photons in output 0 of
$F_h$ gives the map
\begin{equation}\label{eq:auxiliary-map}
 \sqrt{\frac{h!}{h^h}}\,J P_A.
\end{equation}
Indeed each auxiliary column has amplitude $h^{-1/2}$ at that output.
Bosonic symmetrization supplies $\sqrt{h!}$ and annihilates the
nonsymmetric component. The other auxiliary outputs never reach the
two retained modes, so the success map factors through
\eqref{eq:auxiliary-map}. For a normalized auxiliary-symmetric input,
both its success probability and the identical-photon reference are
multiplied by $h!/h^h$. For a general input, the same ratio is multiplied
by $\|P_A\psi\|^2\le1$, after normalizing its nonzero projection.
Every state in the one-mode domain has a normalized symmetric preimage.
Taking suprema proves both equalities. This argument does not identify
absolute probabilities or optima restricted to product inputs.
\end{proof}

\section{Why one coefficient per output count suffices}\label{sec:proof}

We first express the probability as a matrix on internal assignments.
Expanding the two output rows separates the photon counts. The cyclic
symmetry then turns different counts into orthogonal directions within
each nonconstant symmetry type. The remaining task is to order the
eigenvalues belonging to the same count. Each auxiliary input gives
an average of adjacent entries followed by a common rescaling. These
operations preserve the required order.

\subsection{From assignments to permutation matrices}\label{sec:assign}

Write $S_n$ for the group of permutations of $I$. For a matrix $H$ on $I$ set
\[
 u_g(H)=\prod_{i\in I} H_{i,g(i)},\qquad
 \per(H)=\sum_{g\in S_n}u_g(H),\qquad
 \Pi(H)_{\sigma,\tau}=u_{\tau\sigma^{-1}}(H).
\]
Thus $\Pi(H)$, the Schur power, is indexed by all permutations.
Use $H_{il}=w_i^*w_l$. If $\alpha,\beta$ are assignments of internal
basis labels, the matrix of the success event has entries
\begin{equation}\label{eq:assign}
 L_{\alpha,\beta}
 =\sum_{g:\,\beta_{g(i)}=\alpha_i\ \forall i}u_g(H).
\end{equation}
Indeed in the tensor description of bosons the incident state for
$\alpha$ is the normalized symmetrization of the $n$ single-particle
vectors $\ket{i}\otimes\ket{\alpha_i}$. They are orthonormal by
distinctness of the input ports. The normalized sum over their $n!$
orderings has coefficient $1/\sqrt{n!}$. After propagation and projection
replace $\ket{i}$ by $w_i$. In the inner product of two such sums there
are $n!$ pairs of orderings for each relative matching $g$, giving
\eqref{eq:assign}. Thus $p_\eta(\psi)=\psi^*L\psi$ and
$\pr(\eta)=\per(H)$. This is the assignment description of
\cite[Eqs.~(16)--(19)]{PCN}.
For two internal labels with occupations $(r,n-r)$, index assignments
by the $r$-subsets carrying the first label. Write $S^c=I\setminus S$,
and let $H[S,T]$ denote the submatrix with rows $S$ and columns $T$.
Then
\[
 L_{S,T}=\per(H[S,T])\,\per(H[S^c,T^c]).
\]
This is the matrix studied by Pate \cite[Sec.~3]{Pate}; its $r=1$
case is the matrix considered by Bapat and Sunder \cite{BS}.

Let $N(g)$ send a basis assignment to the assignment with the label at
$i$ moved to $g(i)$. Then $L=\sum_g u_g(H)N(g^{-1})$.
Each fixed occupation gives an invariant subspace. Taking all internal
labels distinct realizes the regular action (permutations acting on
themselves by left multiplication), with matrix $\Pi(H)$ for $L$.

A unitary representation assigns a unitary matrix $\rho(g)$ to each
permutation, with $\rho(gt)=\rho(g)\rho(t)$. It is irreducible if
there is no common invariant subspace other than zero and the whole
space. In finite dimension repeated orthogonal splitting gives a sum
of irreducibles, since the orthogonal complement of an invariant
subspace is invariant too. For an irreducible representation of
dimension $f$ put
\begin{equation}\label{eq:F}
 F_\rho(H)=\sum_g u_g(H)\rho(g).
\end{equation}
We call this a Schur block. Every irreducible complex representation
of $S_n$ admits a real orthogonal model \cite[pp.~114--124]{James}.
We use such models in the calculations below. On an irreducible
summand represented in a real orthogonal model $\rho$, the block of
$L$ is
\[
 \sum_{g\in S_n}u_g(H)\rho(g^{-1})
 =\sum_{g\in S_n}u_g(H)\rho(g)^T=F_\rho(H)^T.
\]
The regular action contains
every irreducible representation, so no internal space gives a larger
probability than the top eigenvalue of $\Pi(H)$. This also covers
arbitrary internal Hilbert spaces by approximation with finite sums of
basis tensors. We will see directly that every contributing type occurs
with two internal labels.

For a complex positive semidefinite matrix $H$, the permanent-on-top
assertion is that the largest eigenvalue of its Schur power equals
$\per(H)$. Writing $\lambda_{\max}$ for the largest eigenvalue,
the preceding optimization gives
\begin{equation}\label{eq:pot}
 R_{U,\eta}=\frac{\lambda_{\max}(\Pi(H))}{\per(H)}.
\end{equation}
Thus $R_{U,\eta}>1$ is exactly a violation of that assertion for the
optical Gram matrix $H$ \cite[Eqs.~(6)--(8)]{ShchOpt}.

Scaling each $w_i$ by $s_i$ multiplies every $u_g$ by
$\prod_i|s_i|^2$. For the spectral calculation remove the column
prefactors in \eqref{eq:device} and let $G$ be the Gram matrix of
\begin{equation}\label{eq:ring}
 v_a=(\sqrt\eta,\omega^a)^T\quad(a\in Q),\qquad
 v_b=(1,0)^T\quad(b\in A).
\end{equation}
We allow $\eta\ge0$ and $h\ge0$ for this matrix calculation.
The formulas for ratios are unchanged whenever the removed factors
are nonzero.

\subsection{The subset spaces}

Let $\cM_d$ be the complex space with orthonormal basis $e_S$, indexed
by the $d$-subsets $S$ of $I$. We identify $e_S$ with the input
assignment $\ket{S}$ defined in Section~\ref{sec:state}: horizontal
polarization on $S$ and vertical polarization on $I\setminus S$.
Write $N_d(g)$ for the action that permutes the input labels. Let $U$ send
a basis set to the sum of the sets obtained by adding one element, and
$D=U^*$ delete one element. At the two ends take the missing map to be
zero. At level $d$,
\begin{equation}\label{eq:comm}
 DU-UD=(n-2d)\,\mathrm{Id}.
\end{equation}
The off-diagonal exchanges cancel, leaving $n-d$ additions and $d$
deletions on the diagonal.

\begin{lemma}\label{lem:subset}
For $0\le k\le n/2$ put $\cW_k=\ker(D|_{\cM_k})$. Then
\[
 \cM_d=\bigoplus_{k=0}^{\min(d,n-d)} U^{d-k}\cW_k
\]
is an orthogonal sum of inequivalent irreducible spaces of dimensions
$f_k$. Denote the projections by $P_{d,k}$. The last projection
$P_{d,K}$, $K=\min(d,n-d)$, has entries
\begin{equation}\label{eq:projector}
 (P_{d,K})_{S,T}=\frac{f_K}{\binom nK}
           \frac{(-1)^{e(S,T)}}{\binom{n-K}{e(S,T)}} .
\end{equation}
\end{lemma}

\begin{proof}
Equation \eqref{eq:comm} gives $\norm{Ux}^2=\norm{Dx}^2+(n-2d)\norm{x}^2$,
so $U$ is injective below the middle level. Taking adjoints gives
$\dim\cW_k=f_k$. For $x\in\cW_k$, induction gives
\[
 DU^r x=r(n-2k-r+1)U^{r-1}x .
\]
For $x,y\in\cW_k$ and $0\le r\le n-2k$, it follows that
\[
 \langle U^r x,U^r y\rangle
 =\frac{r!\,(n-2k)!}{(n-2k-r)!}\langle x,y\rangle.
\]
Thus each raising map scales inner products by a common positive factor.
Consequently each chain is nonzero up to level $n-k$ for $x\ne0$,
and vanishes thereafter. At a common level two chains starting at
different levels are orthogonal, by moving powers of $U$ across the
inner product until $D$ acts on a kernel vector. The dimensions sum to
$\binom nd$. Two ordered pairs of $d$-subsets belong to the same permutation
orbit exactly when their subset distances agree. The matrices
commuting with all $N_d(g)$ are constant on each such orbit, so their space has
dimension $\min(d,n-d)+1$. The displayed summands are invariant, and
their projections already give this many independent matrices.
A further splitting or an intertwiner between distinct summands would
give another independent matrix. This proves the irreducibility and
inequivalence, also across $k$ by taking $d=\lfloor n/2\rfloor$.
For $d=K$ a column of $P_{K,K}$ indexed by $T$ is a function $p_e$
of distance. For a $(K-1)$-set having $r$ elements outside $T$, the
kernel condition gives
$(r+1)p_r+(n-K-r)p_{r+1}=0$ for $0\le r<K$.
The trace fixes $p_0=f_K/\binom nK$. This proves \eqref{eq:projector}.
Complementation intertwines the two levels and preserves distance, so
the formula also holds for $d>K$.
\end{proof}

\begin{remark}[Partition label and signed vector]\label{rem:tableau}
For comparison with standard partition notation, the irreducible space
$\cW_k$ has label $(n-k,k)$. The following argument identifies this
label with our kernel construction.
A tableau of shape $(n-k,k)$ fills two left-aligned rows of these
lengths with the input labels, each appearing once. Its tabloid
forgets the ordering within each row and is therefore identified with
the $k$-subset in the second row. Thus $\cM_k$ is the usual permutation
module $M^{(n-k,k)}$. For a tableau $T$, write $\{T\}$ for its
tabloid and let $C_T$ be the group generated by swaps within its
two-entry columns. The associated polytabloid is
\[
 e_T=\sum_{\sigma\in C_T}\operatorname{sgn}(\sigma)\,\sigma\{T\},
\]
where $\operatorname{sgn}(\sigma)$ is the permutation sign. Its $2^k$
terms are distinct, so it is nonzero. Applying $D$ cancels terms in
pairs, giving $e_T\in\cW_k$. The span of these polytabloids is the
Specht module $S^{(n-k,k)}$ \cite[Chs.~3--4, pp.~8--17]{James}.
Since $\cW_k$ is already known to be irreducible, this identifies
$\cW_k=S^{(n-k,k)}$. These are the two-row types $(n-k,k)$, where
$k$ is the second row length.

\end{remark}

\subsection{The spectrum at a specified output count}

Put $a_0(\varnothing)=1$ and use the definition of $a_d$ in
Section~\ref{sec:state} for $1\le d\le q$. Write
$E_{d,k}=\norm{P_{d,k}a_d}^2$ for a present type and zero otherwise.
Denote the block for $\cW_k$ by $F_k$. The following argument extends
the expansion for the case $h=0$ in \cite[Thm.~11.6]{Schubr}.

\begin{proposition}\label{prop:spec}
The constant type gives
$\per(G)=n!(\eta^q+1/B)$. For $k\ge1$ the nonzero eigenvalues of
$F_k(G)$ are the nonzero entries of the list
\begin{equation}\label{eq:eigen}
 \frac{n!}{f_k}\eta^{q-d}E_{d,k},\qquad
 k\le d\le\min(q,n-k).
\end{equation}
All irreducible types outside the subset spaces give zero.
In the assignment space $\cM_d$ the vector
$\overline{P_{d,k}a_d}$, when nonzero, realizes the corresponding
entry for the success operator with columns \eqref{eq:ring}.
\end{proposition}

\begin{proof}
Expanding each inner product into contributions from the two kept modes gives
\begin{equation}\label{eq:expansion}
 u_{g^{-1}}(G)=
 \sum_{d=0}^q \eta^{q-d}\, a_d^* N_d(g)a_d .
\end{equation}
Indeed the $d$ inputs paired in mode 1 must be Fourier inputs on both
sides. Each of the other $q-d$ Fourier inputs on either side contributes
$\sqrt\eta$. Equivalently, each summand is the inner product for the
event with exactly $d$ photons at output 1. The average of $N_d(g)$
over $g$ projects onto the constant vector, so the contribution to
$\per(G)$ is
$n!\eta^{q-d}|\sum_S a_d(S)|^2/\binom nd$. The identity
$\prod_{a=0}^{q-1}(1+\omega^a z)=1-(-z)^q$ leaves only $d=0,q$.
Restoring the prefactors gives \eqref{eq:prob}.

Identify all copies of $\cW_k$ by real isometries from the same
space, obtained by normalizing the powers of $U$ in
Lemma~\ref{lem:subset}. In these coordinates let $b_{d,k}$ represent
$P_{d,k}a_d$. Multiplying \eqref{eq:expansion} by the representation
matrix of $g$ and summing gives the assignment block
\[
 F_k(G)^T=\frac{n!}{f_k}\sum_d
       \eta^{q-d}\,\overline{b_{d,k}}\,b_{d,k}^{T}.
\]
For a real orthogonal irreducible representation $\rho$ of dimension
$f$, Schur orthogonality gives
\[
 \sum_{g\in S_n}\rho(g)_{ab}\rho(g)_{ce}
 =\frac{n!}{f}\,\delta_{ac}\delta_{be},
\]
where $\delta$ is the Kronecker delta. The corresponding sum vanishes
for inequivalent irreducible representations. Expanding
$b_{d,k}^*\rho(g)b_{d,k}$ and applying this identity gives the displayed
rank-one formula and proves the vanishing of the remaining types. The cyclic shift $a\mapsto a+1\bmod q$ fixing $A$
acts on $a_d$ with eigenvalue $\omega^{-d}$. The projections and the
normalized raising maps respect this action, so the nonzero $b_{d,k}$
have the same eigenvalues in their common space. These eigenvalues
are distinct for $d=1,\ldots,q$. For $k>0$ the term $d=0$ is absent.
The $b_{d,k}$ are therefore orthogonal for distinct counts, and so
are their conjugates, which span the ranges of the rank-one summands.
This proves both claims about eigenvalues and vectors.
\end{proof}

Here $d$ counts photons at output 1; it need not equal the number
of horizontally polarized input photons. The assignment space
$\cM_r$, with $r$ horizontal and $n-r$ vertical labels, contains type
$k$ precisely when $k\le\min(r,n-r)$. Whenever this condition holds,
its type-$k$ block has the same spectrum, including every nonzero
eigenvalue of that type listed in \eqref{eq:eigen}. Thus fixing the
input polarization count restricts the available types $k$, rather
than requiring $d=r$.

For $d=q-j$, our goal is now to compute
\begin{equation}\label{eq:mass}
 c_{h,j,k}=B E_{d,k}/f_k.
\end{equation}
Division of \eqref{eq:eigen} by $\per(G)$ then produces precisely
$c_{h,j,k}\eta^j/(1+B\eta^q)$. For $k=0$ formula \eqref{eq:mass}
records just the contribution at that count, with $c_{h,0,0}=1$ and
$c_{h,j,0}=0$ for $j>0$.

For fixed $q,j$ define rational numbers $c_{h,j,k}$ for $0\le k\le K$,
allowing $h=0$ during the calculation. Entries outside their range are
zero. Start with $c_{0,0,0}=1$. For $j>0$ set
\begin{equation}\label{eq:initial}
 c_{0,j,0}=0,\qquad
 c_{0,j,k}=\frac{q(j-1)!(d-1)!}{(k-1)!(q-k)!}
 \quad(1\le k\le\min(d,j)).
\end{equation}
Increase $h$ one at a time, using $n=q+h$ at that step, by
\begin{equation}\label{eq:rec}
 c_{h,j,k}=
 \frac{(n-d-k)(n+1-k)c_{h-1,j,k}
             +k(d+1-k)c_{h-1,j,k-1}}{h(n+1-2k)} .
\end{equation}
For $h\ge1$ and $1\le k\le K$, each coefficient $c_{h,j,k}$
determines an attainable enhancement
$c_{h,j,k}\eta^j/(1+B\eta^q)$.
For fixed $j$, these coefficients are nondecreasing in $k$, so only
the last entry $C_j=c_{h,j,K}$ is needed for the unrestricted optimum.
Equation~\eqref{eq:mass} gives their geometric interpretation as
normalized squared projection norms.

\subsection{Adding an auxiliary input}

For $h=0$, \eqref{eq:mass} is \eqref{eq:initial} by Schubr's
two-mode spectrum \cite[Thm.~11.6]{Schubr}. In the notation of \cite{Schubr}, take
$x=\eta/(1+\eta)$, $y=1/(1+\eta)$ and $\zeta=\omega^{-1}$, and
multiply the eigenvalues by $(1+\eta)^q$ to undo the normalization.
We include the calculation in Appendix~\ref{app:ring}.
We next show that the quantities in
\eqref{eq:mass} obey \eqref{eq:rec}.

Adjoin a new auxiliary port $b$ to $n-1$ old ports. A vector on old
$d$-sets extends by zero on sets containing $b$, exactly the extension
used for $a_d$. Write $U_o,D_o$ for the old maps and $Jx$ for adjoining
$b$ to every set of $x$. Fix an old kernel vector $x$ at level $l$,
put $r=d-l$, $m=n-1-2l$, and suppose $0\le r\le m$.
Its old vector $U_o^r x$ contributes to just the new types $l,l+1$.
If $r=0$, the zero extension of $x$ is still killed by $D$, so it
lies entirely in new type $l$. For the two-lift calculation assume
$r>0$, which implies $m>0$. Since $Dx=0$,
\[
 U^r x=U_o^r x+rJ U_o^{r-1}x .
\]
Here $D(Jx)=x$ and $D(U_o x)=mx$, since $D_o x=0$.
Thus $Jx-U_o x/m$ is killed by $D$. Applying $U^{r-1}$ to it gives
$-U_o^r x/m+(1-(r-1)/m)J U_o^{r-1}x$.
These two vectors span the two displayed components for $x\ne0$.
They lie in orthogonal types.
Within an old kernel space, both lifts preserve orthogonality: the
first is the inclusion, and, when $m>0$, the second lift
$x\mapsto Jx-U_o x/m$ scales inner products by $1+1/m$.
For the two old types contributing to new type $k$, when both are
present, let $x_k,x_{k-1}$ be old kernel vectors. Their new kernel
vectors are $x_k$ and $Jx_{k-1}-U_o x_{k-1}/(n+1-2k)$.
These are orthogonal because
\[
 \langle x_k,Jx_{k-1}\rangle=0,\qquad
 \langle x_k,U_o x_{k-1}\rangle
 =\langle D_o x_k,x_{k-1}\rangle=0.
\]
The first equality follows from disjoint supports. Applying
$U^{d-k}$ preserves this orthogonality by Lemma~\ref{lem:subset}.
Hence the squared norms of the contributions add without cross terms.

For $r>0$ we have $\langle U_o^r x,U^r x\rangle=\norm{U_o^r x}^2$
because the added term contains $b$. Using also
$\norm{U_o^r x}^2=r(m-r+1)\norm{U_o^{r-1}x}^2$, the fraction
of the squared norm of $U_o^r x$ projected onto the new type $l$ is
\[
 \frac{\norm{U_o^r x}^2}{\norm{U^r x}^2}
 =\frac{m-r+1}{m+1}=\frac{n-d-l}{n-2l}.
\]
The complementary fraction $r/(m+1)$ goes to $l+1$.
For $r=0$ the fractions are 1 and 0, as already established. Combining
the two cases, the new squared norm for $k$ receives the fractions
\[
 \frac{n-d-k}{n-2k}\quad\text{from old }k,\qquad
 \frac{d+1-k}{n+2-2k}\quad\text{from old }k-1,
\]
omitting absent types, in particular the first term if $n=2k$.
For clarity, writing $f_k(n)$ for the dimension at order $n$, the
ratios $f_k(n-1)/f_k(n)$ and $f_{k-1}(n-1)/f_k(n)$ are respectively
\[
 \frac{(n-2k)(n+1-k)}{n(n+1-2k)},\qquad
 \frac{k(n+2-2k)}{n(n+1-2k)}
\]
where present. The factor $B$ grows by $n/h$. Substituting these
ratios into \eqref{eq:mass} gives \eqref{eq:rec}.

\begin{proof}[Completion of the proof of Theorem~\ref{th:opt}]
For $j>0$ the initial list is increasing from zero, since consecutive
positive entries have ratio $(q-k)/k$ from $k$ to $k+1$. The two
weights in \eqref{eq:rec} are nonnegative and sum to $(j+h)/h$,
independently of $k$. After division by this common factor the new
entry at $k$ lies between the old entries at $k-1$ and $k$. If the
range extends by one, the weight of the absent old entry is zero.
The new entries are therefore nondecreasing, with positive last entry.
For $j=0$ the initial singleton $1$ gives all ones by the same rule.
When $K=j+h\le d$ only the term from $K-1$ survives at the last
position. Its factor is $(j+h)/h$, and the initial last entry is
$q/d$. Multiplication gives \eqref{eq:easy}.

By Proposition~\ref{prop:spec} each count now needs only its largest
available $k$. Lemma~\ref{lem:subset} and \eqref{eq:mass} give exactly
the unit vector \eqref{eq:state}. This proves \eqref{eq:fixed}.
The $j=0$ term is maximal at zero. For $j>0$ the derivative of
$\eta^j/(1+B\eta^q)$ has the sign of $j-dB\eta^q$ for $\eta>0$.
Since $B\ge q+1$ and $j\le q-1$, its maximum is inside $(0,1)$.
Substitution proves \eqref{eq:joint}. The closed expression
\eqref{eq:R2} for the last coefficient is derived in
Section~\ref{sec:positive-coefficient} below.
\end{proof}

\section{A finite comparison with separable inputs}\label{sec:separable}

The unrestricted solution uses a projection onto an input symmetry space.
For products we use a phase-adjusted polarization at each Fourier port.
Its probability is a positive sum. Pairing terms around the winning
unrestricted count gives Theorem~\ref{th:finite} without an asymptotic estimate.

\subsection{A positive formula for the last coefficient}\label{sec:positive-coefficient}
We prove \eqref{eq:Sj}--\eqref{eq:R2} from the spectral construction,
and obtain the bounds
\begin{equation}\label{eq:Sj-bound}
 1\le S_j\le\frac q{\max(j,q-j)}\le2.
\end{equation}
Put $d=q-j$ as before.
Insert \eqref{eq:projector} into $E_{d,K}=a_d^*P_{d,K}a_d$.
There are $\binom qd\binom de\binom je$ ordered pairs of Fourier
$d$-sets at distance $e$. Their mean phase is
$(-1)^e/\binom{q-1}e$ by \eqref{eq:distance}, canceling the projection
sign. Now $B\binom qd/\binom nK=\binom{j+h}h$ and $n-K=D_j$
give the identity. For the bound cancel the larger numerator binomial
against $\binom{D_j}e$. With $a=\min(j,d)$ and $b=\max(j,d)$,
\[
 \sum_{e=0}^{a}\frac{\binom ae}{\binom{q-1}e}=\frac qb.
\]
After reversing $e$, this is the identity
$\sum_{r=0}^a\binom{b-1+r}{b-1}=\binom qb$ with factorials canceled.
If $d\ge j+h$ the cancellation is exact, so $S_j=q/d$.

\begin{corollary}[Optimal absolute success probability]\label{cor:absolute-probability}
For every fixed pair of integers $q\ge2$ and $h\ge1$,
\begin{equation}\label{eq:absolute-maximum}
 \max_{0\le\eta\le1}p_U(\eta)
 =\max_{0\le\eta\le1}p_P(\eta)
 =\max_{0\le\eta\le1}\pr(\eta)
 =\frac{q!\,h!}{q^q h^h}.
\end{equation}
In each case, $\eta=0$ is the unique maximizing splitter setting.
Identical photons attain this value.
\end{corollary}

\begin{proof}
Put $c=q!h!/(q^q h^h)$ and fix $0<\eta<1$.
Equations~\eqref{eq:prob}--\eqref{eq:fixed} express $p_U(\eta)/c$
as the maximum of
\[
 (1-\eta)^h+B\eta^q(1-\eta)^h,\qquad
 S_j\binom{j+h}{j}\eta^j(1-\eta)^h\quad(0\le j<q).
\]
The $j=0$ candidate is $(1-\eta)^h<1$. For $j\ge1$,
\eqref{eq:Sj-bound} gives $S_j<2$ unless $2j=q$.
In that case $D_j=j+h>j$, so the cancellation proving
\eqref{eq:Sj-bound} is strict already at $e=1$, again giving $S_j<2$.
If $m_i=\Prob(\operatorname{Bin}(j+h,\eta)=i)$, then
\[
 \frac{m_{j-1}m_{j+1}}{m_j^2}
 =\frac{jh}{(j+1)(h+1)}\ge\frac14.
\]
Consequently $m_{j-1}+m_{j+1}\ge m_j$, so $m_j\le1/2$ and
every positive-index candidate $S_jm_j$ is strictly below one.

For the first candidate, take $q+h$ independent Bernoulli trials with
success probability $\eta$. Let $E$ be the event that the first $h$
trials fail, and $F$ the event of exactly $q$ successes.
Their intersection is a single string of probability
$w=\eta^q(1-\eta)^h$. Outside $E\cup F$, choose two strings beginning
with a success and having respectively $q-1$ and $q+1$ successes.
Both exist because $q\ge2$ and $h\ge1$. Their probabilities have
product $w^2$, so $\Prob((E\cup F)^c)\ge2w$.
The first candidate therefore equals
$\Prob(E)+\Prob(F)\le1-w<1$.

At $\eta=0$ the candidate list gives $p_U(0)=c$, attained by
identical photons. At $\eta=1$ all success probabilities vanish.
The inequalities $\pr\le p_P\le p_U$ complete the proof.
\end{proof}

\subsection{Products and the symmetric component}\label{sec:overlap}
For unit internal vectors $u_i$, put $z_i=w_i\otimes u_i$. The
assignment formula gives
\begin{equation}\label{eq:product-permanent}
 p_\eta(u_1\otimes\cdots\otimes u_n)
 =\per\big((z_i^*z_l)_{i,l\in I}\big).
\end{equation}
This standard product-input formula appears in Shchesnovich
\cite[Eq.~(11)]{ShchOpt}; see also Pioge, Novo and Cerf \cite[Eq.~(4)]{PNC}.
Its interpretation through the symmetric component of the postselected
spatial and internal state is discussed in the latter work
\cite[Eqs.~(12)--(19)]{PNC}.

Make distinct monomials $X_1^{m_1}\cdots X_s^{m_s}$ orthogonal, with
squared norms $m_1!\cdots m_s!$. Expansion shows that the squared norm
of a product of linear forms is the permanent of their Gram matrix.
This norm is invariant under unitary changes of coordinates, as is also
seen from symmetrized tensors. For unit factors the permanent is at
least one: rotate each newly multiplied unit form to the first coordinate,
so multiplication increases each squared monomial norm by $m_1+1\ge1$.

Every pure internal product therefore has squared projection at least
$1/n!$ onto the fully symmetric subspace. The success operator divided
by $\pr(\eta)$ is the identity there and has largest eigenvalue
$M=R_{U,\eta}$ on the whole space. Consequently
\begin{equation}\label{eq:strict-product}
 R_{P,\eta}\le M-\frac{M-1}{n!}.
\end{equation}
This is uniform in internal dimension and holds after taking suprema in
$\eta$, with $M=R_U^*$. If $M=1$, identical photons attain the optimum;
otherwise the separable optimum is strictly smaller.

A second projection gives a useful lower bound. Define
\begin{equation}\label{eq:normalization}
 \alpha=\frac hn,\quad\beta=\frac qn,\quad
 p_{\mathrm{scale}}=\frac{n!}{n^n},\quad A=B\beta^q\alpha^h,\quad
 D_\eta=\frac{p_{\mathrm{scale}}}{\pr(\eta)}
       =\frac{A}{(1-\eta)^h(1+B\eta^q)}.
\end{equation}
Here and in the asymptotic analysis $A$ denotes this scalar, not the
auxiliary label set. For $\eta\le\beta$ put $s=\alpha/(1-\eta)$ and
$Z=(\sqrt s\,\HH,\sqrt{1-s}\,\VV)$ in the product of the retained
spatial space and the internal space. Then
\[
 u_i=\sqrt n\,(w_i^*\otimes\mathrm{Id})Z
\]
is unit and $Z^*(w_i\otimes u_i)=1/\sqrt n$. The component of the
symmetrized output along $Z^{\otimes n}$ has probability $n!n^{-n}$.
Hence
\begin{equation}\label{eq:R1}
 p_P(\eta)\ge p_{\mathrm{scale}},\qquad R_{P,\eta}\ge D_\eta
 \quad(0\le\eta\le\beta).
\end{equation}
This is the overlap construction of \cite[proof of Cor.~6.1]{Rates},
specialized to our rows. More generally, maximizing $\prod_i w_i^*Xw_i$
over positive semidefinite $2\times2$ matrices $X$ of trace one,
purifying $X$ and aligning the internal factors with its contractions
gives the product lower bound $n!\max_X\prod_iw_i^*Xw_i$.
Proposition~2.1 of \cite{Rates} bounds the unrestricted probability by
this quantity times $\binom{n+3}{3}$. The dimension four comes from
pairing two copies of the spatial space. That polynomial comparison
already identifies the exponential rates of the two classes.

\subsection{An explicit product at every setting}
Prepare every auxiliary in $\HH$ and Fourier input $a$ in
\begin{equation}\label{eq:phased-product}
 \sqrt p\,\HH+\omega^{-a}\sqrt{1-p}\,\VV,
 \qquad 0\le p\le1.
\end{equation}
Let $R_\eta(p)$ be its enhancement. For $0\le l\le q$ set
\[
 W_l=\binom{l+h}h\eta^l,\qquad
 T_l=\sum_{e=0}^{\min(l,q-l)}
 \frac{\binom le^2\binom{q-l}e}
      {\binom{q-1}e^2\binom{l+h}e}.
\]
For a binomial random variable $L$ with parameters $(q,p)$,
\begin{equation}\label{eq:product-sum}
 (1+B\eta^q)R_\eta(p)
 =\E[W_L T_L]+\eta^q(1-p)^q+p^q.
\end{equation}
To derive this, use the cycle polynomial
\begin{align}\label{eq:cycle-polynomial}
 \prod_{a=0}^{q-1}(X+\omega^{-a}Y+\omega^a Z)
 ={}&\sum_{e=0}^{\lfloor q/2\rfloor}(-1)^e
 \frac{q(q-e-1)!}{e!(q-2e)!}X^{q-2e}(YZ)^e\nonumber\\
 &+(-1)^{q-1}(Y^q+Z^q).
\end{align}
For $q\ge3$ this is the determinant of a cyclic tridiagonal matrix:
its permutations are disjoint adjacent swaps and fixed points, or one
directed full cycle. The number of $e$-swap matchings is
$\binom{q-e}e+\binom{q-e-1}{e-1}$. At $q=2$ expand
$X^2-(Y+Z)^2$ directly.

In output coordinates $(A_H,A_V,B_H,B_V)$ substitute
\[
 X=\sqrt{\eta p}\,A_H+\sqrt{1-p}\,B_V,\quad
 Y=\sqrt{\eta(1-p)}\,A_V,\quad Z=\sqrt p\,B_H,
\]
and multiply by $A_H^h$. Taking $l-e$ copies of $A_H$ from $X$
gives occupations $(h+l-e,e,e,q-l-e)$. They distinguish every $(l,e)$
and differ from the two full-cycle occupations. Squared coefficients
with factorial norms, divided by $q!h!$, are
\[
 p^l(1-p)^{q-l}\eta^l
 \frac{q^2(q-e-1)!^2(h+l-e)!}
 {(l-e)!^2(q-l-e)!q!h!}.
\]
Factoring out the binomial mass at $l$ and $W_l$ proves
\eqref{eq:product-sum}; the full cycles give its last two terms.

\begin{lemma}\label{lem:finite-product}
For $1\le j<q$, $h\ge1$, and $0<\eta<1$, the product
\eqref{eq:phased-product} with $p=j/q$ satisfies
\[
 \E[W_L T_L]\ge\frac{3\sqrt3}{8}W_jS_j.
\]
\end{lemma}
\begin{proof}[Finite assertions of Theorem~\ref{th:finite}]
Appendix~\ref{app:finite} proves the lemma by pairing $j-k$ with
$j+k$, comparing partial sums and inducting in the smaller count.
The last two terms of \eqref{eq:product-sum} are positive here.
Thus this product gives strictly more than $3\sqrt3/8$ of any
nonconstant winning candidate. If the constant wins, including at
$\eta=0$, use identical photons. An unrestricted maximizing setting
exists by Theorem~\ref{th:opt}; evaluating the product there proves
$G^*<8/(3\sqrt3)$. Together with \eqref{eq:strict-product} and
Proposition~\ref{prop:threshold}, this proves every finite assertion in
Theorem~\ref{th:finite}.
\end{proof}

\section{Sharp asymptotics}\label{sec:asymptotics}

The finite bound identifies the exponential rates of the two classes.
To determine sharpness and the smaller fixed-auxiliary gain, we need a
product upper bound uniform in internal dimension. Appendix~\ref{app:gaussian}
forces a near-optimal product close to a two-level configuration, then
controls the Gaussian integral, its tails and the closing spectral gap.
A trial product gives only the lower estimate.

Use $\alpha,\beta,p_{\mathrm{scale}},A,D_\eta$ from \eqref{eq:normalization} and put
$U_\eta=p_U(\eta)/p_{\mathrm{scale}}$, $P_\eta=p_P(\eta)/p_{\mathrm{scale}}$; thus
$R_{U,\eta}=D_\eta U_\eta$ and $R_{P,\eta}=D_\eta P_\eta$.
For $x,y>0$ and $t=x+y<1$ define
\[
 \Ucal(x,y)=\frac1{\sqrt t(1-\min(x,y))},\qquad
 \Pcal(x,y)=\frac1{\sqrt{t(2-t)}(1-xy)}.
\]
Write $f(v)=ve^{1-v}$ for $v\ge0$.
The notation $\olog(b)$ means an error of absolute value at most
$C(\log n)^C b$, independently of internal dimension and input factors.
In the interior regime $C$ may depend on the specified compact parameter
set; at fixed $h$ it may depend on $h$ and the fixed positive bounds for
$\lambda/\log q$.

\begin{lemma}[Optimal product probabilities]\label{lem:product-asymptotics}
Uniformly on compact subsets of $0<\eta<\beta<1$, put
\[
 t=\eta/\beta,\qquad x=\frac{\alpha\eta}{\beta(1-\eta)},
 \qquad y=t-x=\eta(1-x).
\]
As $n\to\infty$,
\begin{equation}\label{eq:interior-values}
 U_\eta=\Ucal(x,y)+o(1),\qquad
 P_\eta=\Pcal(x,y)+\olog(n^{-1/8}).
\end{equation}
The product \eqref{eq:phased-product} with $p=x$ attains the second value
to the stated error. For fixed $h\ge1$ and
$\lambda=q(1-\eta)/h\asymp\log q$,
\begin{equation}\label{eq:product-fixed-model}
 P_\eta=\max_{1/2\le v\le2}
 \frac{f(v)^h}{1-v/\lambda+(v/\lambda)^2}+\olog(q^{-1/8}).
\end{equation}
Here $\asymp$ means bounded above and below by positive constant multiples.
Let $v_\lambda\in[1/2,2]$ attain the maximum in
\eqref{eq:product-fixed-model}. Then the product
\eqref{eq:phased-product} with $p=v_\lambda/\lambda$ has normalized
success probability $P_\eta+\olog(q^{-1/8})$.
\end{lemma}

The product assertions of Lemma~\ref{lem:product-asymptotics} are proved
in Appendix~\ref{app:gaussian}. We prove its unrestricted interior
assertion here; the mode estimate will also prepare the optimization
over the splitter.

\begin{proof}[Unrestricted interior assertion of Lemma~\ref{lem:product-asymptotics}]
For $1\le j<q$, put $d=q-j$ and let \(x_j=j/q,\ y_j=dj/[q(j+h)]\).
The successive ratios in \(S_j\) are
\((d-e)(j-e)/[(D_j-e)(q-1-e)]\), decreasing weakly since each
factor is. The first is \(q\min(x_j,y_j)/(q-1)\le q/[2(q-1)]\).
When $j,d\to\infty$, for each fixed \(e\) the difference from \(\min(x_j,y_j)\) tends
to zero. A geometric majorant therefore gives
\(S_j=(1-\min(x_j,y_j))^{-1}+o(1)\). If \(\min(j,d)\) stays
bounded, the first ratio tends to zero as \(n\to\infty\), including
bounded \(q\) with \(h\to\infty\). For $j=0$, the sum consists only
of its $e=0$ term, so $S_0=1$.

The ratio \(W_j/W_{j-1}=(j+h)\eta/j\) puts a mode at
\(j_0=\lfloor h\eta/(1-\eta)\rfloor\), so \(j_0/q=x+O(1/q)\).
Outside any fixed proportional neighborhood there is an intervening
interval of order \(q\) consecutive ratios bounded away from one in
the direction of decay. Thus the maximizing \(W_j S_j\) has
\(j/q=x+o(1)\), giving \(y_j=y+o(1)\). Bound it below by the
mode term and above using \(W_{j_0} S_j\) at that maximizer. Stirling
at the mode gives
\((1-\eta)^hW_{j_0}\sim(2\pi h\eta)^{-1/2}\), while
\(A\sim(2\pi n\alpha\beta)^{-1/2}\). The constant candidate divided
by \(p_{\mathrm{scale}}\) in probability units contributes
\((1-\eta)^h/A+(\eta/\beta)^q((1-\eta)/\alpha)^h\), exponentially
small by strict weighted AM--GM for the second term. This proves
the unrestricted value in \eqref{eq:interior-values}.
\end{proof}

\subsection{Fixed auxiliary count}

Define \(g(x)=x^x(1-x)^{1-x}\) continuously at 0 and 1. Let
\(z_n=B^{-1/q}\). Maximizing each term first in \(w=B\eta^q\)
gives the retuned candidate list
\begin{equation}\label{eq:retuned-candidates}
 H_j S_j g(j/q),\qquad H_j=\binom{j+h}h z_n^j
 \quad(0\le j<q),
\end{equation}
including the value 1 at \(j=0\). This follows from the maximization
of \(w^{j/q}/(1+w)\) at \(w=j/(q-j)\).

\begin{proof}[Proof of Theorem~\ref{th:fixedh}]
For fixed \(h\), \(\log B=h\log q-\log h!+O_h(1/q)\).
For \(v=j\log q/q\) in a compact subinterval of \((0,\infty)\),
\[
 (\log q/q)^h H_j S_j g(j/q)\longrightarrow v^h e^{-hv}/h!
\]
in the sense of uniform additive error. Indeed \(S_j=q/(q-j)\)
eventually there and \(g(j/q)\to1\). At all \(j\), the left side is
bounded by \(2(v+h\log q/q)^h e^{-hv/2}/h!\) for large \(q\).
This removes both tails. The limiting maximum at \(v=1\) is unique
and integer rounding gives it asymptotically. Consequently
\[
 R_U^*\sim\frac1{h!}\left(\frac q{e\log q}\right)^h,
 \qquad j_*\sim q/\log q .
\]
At an unrestricted optimizer \(w\sim1/\log q\). This and the trial
choice \(w=1/\log q\) give \(q(1-\eta)\sim h\log q\) by taking
logs, so eventually \(\eta\le\beta\). Substitution into \eqref{eq:R1} gives
a product lower bound asymptotic to the same equivalent. This proves
\(G^*\to1\) and \(G_{\eta_U}\to1\) without the Gaussian estimates.

To obtain the correction, any setting within factor \(1-o(1)\) of
\(R_U^*\) must have a winning index asymptotically optimal in \eqref{eq:retuned-candidates},
hence \(j/q\sim1/\log q\). Its factor \(w^{j/q}/(1+w)\) tends to
one. Indeed its maximum tends to one and the ratio to that maximum
must tend to one. For any fixed \(\epsilon>0\) this function decreases
on \([\epsilon,\infty)\) eventually, so \(w\to0\). Then
\((j/q)\log w\to0\), giving \(\lambda\sim\log q\).

Throughout \(\lambda\asymp\log q\), write \(v=\lambda j/q\).
The uniform probability bound \eqref{eq:fixed-spectral-bound} decays at the two ends of the
\(v\)-range, and the nearest integer to \(q/\lambda\) gives value
tending to one. On compact positive ranges,
\[
 \frac{(1-\eta)^h}{A} W_j
 =f(v)^h(1+O_{\log}(1/q)),\qquad S_j=(1-v/\lambda)^{-1}.
\]
Here \(\binom{j+h}h=(j^h/h!)(1+O_h(1/j))\) and
\(j\log\eta=-hv+O_{\log}(1/q)\). The winning \(v\) tends to one.
Rounding \(qv/\lambda\) changes the smooth expression by
\(O_{\log}(1/q)\). For products, use the fixed-$h$ product bound \eqref{eq:fixed-product-upper} with \(v=\lambda s\).
The denominator \(1-s+s^2\ge3/4\) removes both tails, and then
\(v\to1\) at the maximum by the unique maximum of \(f\).
The lower construction leading to \eqref{eq:trial-integrand} applies
throughout \([1/2,2]\).
Together with Lemma~\ref{lem:product-asymptotics}, this proves
\[
 \begin{aligned}
 U_\eta&=\max_{1/2\le v\le2}\frac{f(v)^h}{1-v/\lambda}
                +O_{\log}(q^{-1/8}),\\
 P_\eta&=\max_{1/2\le v\le2}\frac{f(v)^h}{1-v/\lambda+(v/\lambda)^2}
                +O_{\log}(q^{-1/8}).
 \end{aligned}
\]
Evaluating the pointwise ratio \(1+(v/\lambda)^2/(1-v/\lambda)\)
at each maximizer brackets the ratio of the two maxima. The errors
are \(o(\lambda^{-2})\). Hence \(G_\eta-1\sim\lambda^{-2}\).

A product maximizer is near-optimal also for unrestricted enhancement
by the leading-order comparison just proved. Every $n$-factor product
can be represented in $\C^n$ with the same Gram matrix and success
probability. Thus the supremum over internal dimensions reduces to
products of unit vectors in $\C^n$. To see why the product supremum
is attained for large $q$, use compactness of this product of unit
spheres. After cancellation the enhancement extends continuously to
\(\eta=1\). A maximum at that excluded endpoint for infinitely many sizes
would permit near-optimal settings arbitrarily close to 1 at those sizes,
contrary to localization. Alternatively take optimizing sequences with
relative error \(o((\log q)^{-2})\). At respective optimal settings
\(\eta_U,\eta_P\) the ordering is
\[
 G_{\eta_P}\le G^*\le G_{\eta_U}.
\]
At both settings $\lambda\sim\log q$, so the bracketing proves the
gain equivalent in Theorem~\ref{th:fixedh}. Multiplying by the common
leading enhancement equivalent gives the difference, also at either
optimizing setting. This completes the proof.
\end{proof}

\subsection{Proportional input counts}

\begin{theorem}\label{th:proportional}
Suppose $n\to\infty$ and the actual fraction $\alpha=h/n$ stays in a
compact subinterval of $(0,1)$. With $\beta=1-\alpha$, define
\[
 t=\alpha^{\alpha/\beta},\quad z=\beta t,\quad
 x=\frac{\alpha t}{1-z},\quad y=t-x.
\]
Then, uniformly in that fraction,
\begin{equation}\label{eq:proportional}
 R_X^*\sim\mathcal X(x,y)g(x)
 (2\pi n\alpha\beta)^{-(1-x)/2}(1-z)^{-h},
 \quad (X,\mathcal X)=(U,\Ucal),(P,\Pcal).
\end{equation}
Let $\eta_X$ be any setting maximizing the enhancement $R_{X,\eta}$,
for $X=U,P$. Then
\[
 B\eta_X^q=\frac{x}{1-x}+o(1),\qquad
 G^*=\frac{\Ucal(x,y)}{\Pcal(x,y)}+o(1),
\]
and, for both $X=U,P$,
\[
 G_{\eta_X}=\frac{\Ucal(x,y)}{\Pcal(x,y)}+o(1).
\]
Every quantity on the right uses the actual $h/n$.
\end{theorem}

\begin{proof}
Use $t,z,x,y$ as defined in the theorem; in particular $y=z(1-x)$.
Here \(z_n=zA^{-1/q}\). Since \(z\) stays strictly inside \((0,\beta)\),
the mode calculation above applied at \(z_n\) gives \(j/q=x+o(1)\)
for every candidate within a fixed positive factor of the largest in \eqref{eq:retuned-candidates}.
Indeed \(1/2\le S_j g(j/q)\le2\), and the mode grows exponentially
by Stirling. For any setting giving this order of enhancement, its
winning candidate is also competitive after retuning. Then
\(w=B\eta^q\) stays in a compact subinterval of \((0,\infty)\)
because \(w^{j/q}/(1+w)\) vanishes at the two extremes uniformly for these
indices. This applies to the product maximum as well by Theorem~\ref{th:finite}. In particular
both types of optimum are interior for large sizes, since near \(\eta=1\)
one has \(w\) arbitrarily close to \(B\to\infty\).

For such \(w\),
\[
 \eta=z\exp(\log(w/A)/q),\qquad
 -h\log(1-\eta)=-h\log(1-z)+x\log(w/A)+O((\log n)^2/n).
\]
Thus \(D_\eta\sim A^{1-x}(1-z)^{-h}w^x/(1+w)\) uniformly.
Apply \eqref{eq:interior-values} at the actual setting and use continuity on compact sets to
replace its arguments by \(x,y\) above. The unique peak in \(w\)
is \(x/(1-x)\). Its separation from the rest of any closed region
away from it is uniform by compactness. This gives
\(B\eta_X^q=x/(1-x)+o(1)\) for both classes and proves \eqref{eq:proportional}. The ratio at either
optimizer and $G^*$ differ by $o(1)$ from
\begin{equation}\label{eq:interior-gain}
 G(x,y)=\sqrt{2-t}\,(1-xy)/(1-\min(x,y)).
\end{equation}
\end{proof}

\subsection{An exponential example and its absolute probability}\label{sec:absolute}

At \((q,h)=(4m,2m)\), \(z=2/(3\sqrt3)\) and \(x=z/[2(1-z)]\).
The full equivalent in $m$ is
\[
 R_X^*\sim\mathcal X(x,y)g(x)
 \left(\frac{3}{8\pi m}\right)^{(1-x)/2}(1-z)^{-2m},
 \qquad (X,\mathcal X)=(U,\Ucal),(P,\Pcal).
\]
Since $n=6m$, the exponential base per photon is $(1-z)^{-1/3}$.
The numerical prefactors of $m^{-(1-x)/2}(1-z)^{-2m}$ are approximately
$0.4630958462$ for unrestricted inputs and $0.3113372173$ for
fully separable inputs, with ratio approximately $1.4874413350$.
This also follows at exponential scale from \eqref{eq:R1} at
\(\eta_m=(3B)^{-1/q}\) and the upper bound \(2(1-z_n)^{-h-1}\)
obtained by summing \(2H_j\) over all nonnegative integers.
For comparison the explicit balanced \(j=m\) state gives
\(R=\binom{3m}m/(3B)^{1/4}\) since \(S_m=4/3\) cancels
\(1+B\eta_m^q\). Its probability is
\(\frac43(4m)!(2m)!(1-\eta_m)^{2m}R/[(4m)^{4m}(2m)^{2m}]\).
The log enhancement per photon tends to
\(H(1/3)/4\), with \(H(a)=-a\log a-(1-a)\log(1-a)\).

More generally, uniformly on compact subsets of $0<\eta<\beta<1$,
Lemma~\ref{lem:product-asymptotics} and Stirling's formula give
\begin{equation}\label{eq:absolute-asymptotics}
 p_U(\eta)\sim\Ucal(x,y)\sqrt{2\pi n}\,e^{-n},\qquad
 p_P(\eta)\sim\Pcal(x,y)\sqrt{2\pi n}\,e^{-n}.
\end{equation}
These probabilities are optimized over the internal states at the
specified setting, including the enhancement-maximizing settings of
Theorems~\ref{th:proportional} and~\ref{th:allocation}. Thus exponential
enhancement over the identical-photon reference coexists with
exponentially vanishing absolute success probability.

\subsection{Optimizing total allocation}

\begin{theorem}\label{th:allocation}
Let $\alpha_0$ be the unique solution specified in Section~\ref{sec:intro},
$\beta_0=1-\alpha_0$, $t_0=1/(2-\alpha_0)$, $x_0=\alpha_0$,
$y_0=t_0-x_0$, and
\[
 K_X=\mathcal X(x_0,y_0)g(x_0)
 (2\pi\alpha_0\beta_0)^{-\beta_0/2},\quad
 L_0=(2-\alpha_0)^{\alpha_0},\quad
 (X,\mathcal X)=(U,\Ucal),(P,\Pcal).
\]
As the integer total size $n$ tends to infinity,
\begin{equation}\label{eq:allocation}
 \max_{\substack{q+h=n\\q\ge2,\ h\ge1}}R_X^*
 \sim K_X n^{-\beta_0/2}L_0^n.
\end{equation}
Every maximizing split satisfies $h=n\alpha_0+o(\sqrt n)$.
Numerically $K_U\approx0.8819716111$, $K_P\approx0.5843217383$.
\end{theorem}

\begin{proof}
Set \(s=1-z\) and \(f_0(\alpha)=-\alpha\log s\).
Since \(t'/t=(\log\alpha+\beta)/\beta^2<0\) and
\(z'=t\log\alpha/\beta<0\), \(t\) decreases from 1 to \(1/e\)
and \(s\) increases from 0 to 1. Direct differentiation gives
\[
 f_0'=(t\log t-s\log s)/s .
\]
If \(s\ge1/e\), its sign is that of \(t-s\).
Otherwise \(1-t<s<1/e\) and \(t>1/2\). The difference
\(t\log t-(1-t)\log(1-t)\) has second derivative
\(1/t-1/(1-t)<0\) and vanishes at both ends of \([1/2,1]\).
Since \(u\log u\) decreases below \(1/e\), this gives \(f_0'>0\).
The unique maximum is therefore at the specified $\alpha_0$.
Here \(t=s>1/e,\ x_0=\alpha_0\), and
\(f_0''=(1+\log t)(t'-s')/s<0\) at this point.
Boundary sequences cannot compete since \eqref{eq:retuned-candidates} gives
\(R_U^*\le2B\le2e^{nH(\alpha)}\) and \(H\to0\) there.

Rounding \(n\alpha_0\) to the nearest integer costs \(O(1/n)\)
in the exponent. Conversely at \(\Delta=\alpha-\alpha_0\to0\),
the log ratio to the right-hand side of \eqref{eq:allocation} is bounded above by
\(-cn\Delta^2+C|\Delta|\log n+o(1)\), by local Lipschitz continuity
and uniformity in \eqref{eq:proportional}. This is at most \(O((\log n)^2/n)+o(1)\)
by completing the square. A maximizing split thus has
\(h=n\alpha_0+o(\sqrt n)\) in either class. This proves \eqref{eq:allocation}. Dividing the two maxima gives
limiting ratio $K_U/K_P\approx1.5094$.
\end{proof}

\subsection{A boundary estimate for retuning}

\begin{lemma}\label{lem:boundary}
Let $q\ge2$, $h\ge1$ and $0<\eta<1$. If a nonconstant candidate
$1\le j<q$ wins in \eqref{eq:fixed}, then
\begin{equation}\label{eq:boundary-gain}
 G_\eta\le\sqrt2\,S_j.
\end{equation}
\end{lemma}

\begin{proof}
Put $d=q-j$, $P=\Prob(\mathrm{Bin}(q,j/q)=j)$ and
$\Phi_r(k)=r!^2/[(r-k)!(r+k)!]$ for $|k|\le r$.
Use $T_l\ge1$ and replace the radical
$\sqrt{\Phi_d(k)/\Phi_{j+h}(k)}$ in the pairing inequality
\eqref{eq:pairing} by its lower bound $\Phi_d(k)$. Define
$H_1(r)=(2r)!\,(e/(4r))^r/r!$ for positive integers $r$.
The resulting convolution bound is
\begin{equation}\label{eq:convolution}
 \frac{\E[W_LT_L]}{W_j}\ge
 P\sum_{|k|\le\min(j,d)}\Phi_j(k)\Phi_d(k)
 =P\frac{\binom{2q}q}{\binom{2j}j\binom{2d}d}
 =\frac{H_1(q)}{H_1(j)H_1(d)}\ge\frac1{\sqrt2}.
\end{equation}
The convolution uses the symmetry of the binomial coefficients.
Stirling gives \(H_1\to\sqrt2\), and the log successive ratio is
\(1+\log(1-u/2)+r\log(1-u)\) with \(u=1/(r+1)\).
The coefficient of \(u^k\) for \(k\ge1\) is
\((1/(k+1)-2^{-k})/k\ge0\), so \(H_1\) increases.
Because $q\ge j,d$, monotonicity and $H_1(r)\le\sqrt2$ prove
the last inequality in \eqref{eq:convolution}. Dividing the winning
candidate by the product lower bound from \eqref{eq:product-sum}
proves \eqref{eq:boundary-gain}.
\end{proof}

\subsection{Largest ratio with separate retuning at one common split}

\begin{theorem}\label{th:retuned}
Let $r_0$ be the unique positive solution of
$(r/(1+r))^r=1-r$. Then $r_0\approx0.3912468085$ and
\begin{equation}\label{eq:retuned-limit}
 \lim_{n\to\infty}\max_{\substack{q+h=n\\q\ge2,\ h\ge1}}G^*
 =\frac{\sqrt{1+r_0}(3-r_0)}2\approx1.5385268798.
\end{equation}
The split is common to both preparation classes in $G^*$.
\end{theorem}

\begin{proof}
For \(r=h/q>0\), Theorem~\ref{th:proportional} and \eqref{eq:interior-gain} give
\[
 t=(r/(1+r))^r,\quad x=rt/(1+r-t),\quad y=t-x .
\]
Writing \(l=\log(1+1/r)\), we have \(t'/t=-l+1/(1+r)<0\).
The sign of \(x'\) is that of \(1-t-r((1+r)l-1)\), positive since
\[
 1-t\ge\sqrt t\,r l,\qquad
 (1+r-\sqrt t)l\le r l(1+l/2)<1 .
\]
Use \(2\sinh(u/2)\ge u\) at \(u=rl\),
\(1-e^{-u/2}\le u/2\), and \(e^l-1=1/r>l+l^2/2\).
Thus \(y\) decreases. At \(x=y\) we have \(t=1-r\), with the
unique positive solution \(r_0\in(1/3,1/2)\) by substitution and
monotonicity of \(x-y\). Before the crossing, \((1-xy)/(1-x)\)
increases with \(x\) and decreases with \(y\), so the gain increases.
For fixed $t=x+y$, symmetry allows us to assume $x\le y$. Since
\[
 \frac{d}{dx}\frac{1-x(t-x)}{1-x}
 =\frac{1-t+2x-x^2}{(1-x)^2}\ge0,
\]
we have $G(x,y)\le\sqrt{2-t}(1+t/2)$, with equality at $x=y$.

After the crossing, $t<2/3$ decreases with $r$. The upper bound
increases with $t$ on this interval, so it decreases with $r$ and
agrees with $G$ at the crossing. This proves the interior optimum.

If \(h/q\to\infty\), the first successive ratio in \(S_j\)
is bounded by \(q/h\) for positive indices, hence \(S_j\to1\).
If \(h/q\to0\), a winning index in \eqref{eq:retuned-candidates} must satisfy \(j/q\to0\).
Indeed for \(k\ge\delta q/2\),
\[
 H_{k+1}/H_k=(1+h/(k+1))B^{-1/q}
 \le \exp[(h/q)(2/\delta-\log(n/h))],
\]
using \(B\ge(n/h)^h\) by its product formula. Multiplying across
at least \(\delta q/2-O(1)\) steps kills all \(j\ge\delta q\)
relative to the maximum even for \(h=1\). Again \(S_j\to1\).
Since \(G^*\le G_{\eta_U}\), Lemma~\ref{lem:boundary} gives limiting
upper bound \(\sqrt2\) at either boundary. The constant winner gives
one directly. Rounding \(nr_0/(1+r_0)\) now proves \eqref{eq:retuned-limit}.
\end{proof}

\section{Earlier constructions and their optimality}\label{sec:one}

\subsection{The six-photon calculation}\label{sec:small-photon-examples}

Take $q=5$, $h=1$. The five candidates other than the constant in
\eqref{eq:fixed} have the same denominator $1+6\eta^5$.
Equations \eqref{eq:initial}--\eqref{eq:rec} give
\[
\begin{array}{c|ccccc}
 j&0&1&2&3&4\\ \hline
 K&1&2&3&2&1\\
 C_j&1&5/2&5&35/6&6\\
 \text{optimal }\eta^5&0&1/24&1/9&1/4&2/3\\
 \text{fifth power of optimal ratio}&1&4/3&3&16807/15552&1536/3125
\end{array}
\]
For $j=2$ the amplitude of a horizontal triple $S$ is
\[
 \frac{\sqrt6}{20}\sum_{\substack{T\subseteq Q\\|T|=3}}
        \frac{(-1)^{e(S,T)}\omega^{-\sum_{a\in T}a}}
             {\binom3{e(S,T)}} .
\]
This is the state identified with He's singlet below. It gives $5\eta^2/(1+6\eta^5)$, as compared with
$(5/2)\eta/(1+6\eta^5)$ for $j=1$. At $\eta^5=1/24$, these give
the enhancements in Table~\ref{tab:six} for three photons of each
polarization and for four horizontal and two vertical photons,
respectively.
The table of fifth powers also shows that the remaining candidates
never reach $4\cdot24^{-2/5}$, and that $3^{1/5}$ is the joint optimum.
For $q=4$ and $h=1$, the maximizing index is $j=2$, with
$d=K=2$ and $C_2=c_{1,2,2}=14/3$. Its enhancement
$14\eta^2/[3(1+5\eta^4)]$ is maximized at $\eta^4=1/5$, giving
$\Ropt(4,1)=7/(3\sqrt5)$, the five-photon value of
\cite[Eq.~(51)]{PCN}. This value is also attainable with three
horizontally and two vertically polarized input photons, since that
assignment space contains type $k=2$. Thus the two-excitation sector
at $q=4$ is optimized by $j=2$, explaining the restriction $q\ge5$
in Proposition~\ref{prop:two}.

\subsection{What the two-excitation constraint costs}

Call a vertically polarized photon an excitation. The sector of two
excitations is the span of assignments with two $\VV$ labels and
$q-1$ labels $\HH$. The next result extends the numerical sector
comparison in \cite[Figs.~3--4]{PCN}.

\begin{proposition}\label{prop:two}
For $q\ge5$ and $h=1$ the largest ratio in the two-excitation sector,
optimized also over the splitter, is $2\eta_*$, where
$\eta_*=(q^2-1)^{-1/q}$. It is attained by $\psi_1$ at $\eta=\eta_*$. At the same
setting $\psi_2$, with three excitations, improves it by the factor
\[
 \frac{R_{\eta_*}(\psi_2)}{R_{\eta_*}(\psi_1)}
          =\frac{3(q-1)}{2(q-2)}\eta_*>1.
\]
\end{proposition}

\begin{proof}
The sector contains precisely $k=0,1,2$. By the discussion after
Proposition~\ref{prop:spec}, the fixed input occupation restricts the
available types, not the output count $d$. Thus in \eqref{eq:joint}
replace $K$ by $\min(K,2)$ to optimize in this sector.

For $j=1$ the coefficient is $2q/(q-1)$ and \eqref{eq:joint} gives
$2\eta_*$. To identify the state explicitly, index by the
\emph{vertical} pair and write $b$ for the auxiliary port. Before
projection the vector is, up to a global phase, $\omega^a$ on
$\{b,a\}$ and zero on Fourier pairs. Its image under $D$ has sum
zero, so $DU$ acts on that image by $n-2=q-1$ by
\eqref{eq:comm}. Subtracting $UD/(q-1)$ applied to the vector projects
it onto $\ker D$. After normalization and a global sign the amplitudes are
\[
 -\sqrt{\frac{q-2}{q(q-1)}}\,\omega^a\quad\text{on }\{b,a\},
 \qquad
 \frac{\omega^a+\omega^{a'}}{\sqrt{q(q-1)(q-2)}}
      \quad\text{on }\{a,a'\}\subset Q .
\]
For a pair at separation $l$, use
$1+\omega^l=2\cos(\pi l/q)\exp(\pi i l/q)$. This recovers the
coefficients in \cite[Eqs.~(58)--(60), (66) and the text preceding
(68)]{PCN}. For even $q$ the amplitude of each diametrically opposite
pair is zero.

We check the competing counts. The $j=0$ entry is at most one.
At $j=q-1$ the coefficient is $q+1$ and the optimized ratio to
the $q$th power is $(1+1/q)(1-1/q)^{q-1}<1$. For $2\le j\le q-2$,
\eqref{eq:rec} gives
\begin{equation}\label{eq:two}
 c_{1,j,2}=
 \frac{q}{\binom{q-2}{j-1}}
 \frac{q(j-1)+2(d-1)/(q-1)}{q-2}
 \le\frac{q(j+1)}{\binom{q-2}{j-1}},
\end{equation}
the upper bound also following by the adjacent averaging rule.
For $q\ge16$ we have $q^2\le2^{q/2}$ by induction, so $2\eta_*\ge\sqrt2$.
At $j=2$, multiplying the exact coefficient by $d/q$ gives at most
$(q+2)/(q-2)\le9/7$. At $j=q-2$ the upper bound in \eqref{eq:two}
and $j/(dB)<1/2$ give at most
$(q-1)2^{2/q}/(q-2)\le (15/14)2^{1/8}<\sqrt2$ for the optimized ratio.
For $3\le j\le q-3$, use
$\binom{q-2}{j-1}\ge\binom{q-2}{2}$ and $d(j+1)\le(q+1)^2/4$.
The result is at most $(q+1)^2/[2(q-2)(q-3)]<1$.
For $5\le q\le15$ the same comparison is finite. To reproduce it,
for each $j=2,\ldots,q-2$ substitute \eqref{eq:two} into
\[
 \left(\frac{d\,c_{1,j,2}}{q}\right)^q
 \left(\frac{j}{d(q+1)}\right)^j .
\]
The maximum over those $j$ is $16807/15552<4/3$ at $q=5$ and is
less than one for each $6\le q\le15$. Also $2^q>q^2-1$ from $q=5$.

Finally \eqref{eq:easy} gives $C_2=3q/(q-2)$ in the unrestricted
problem. Dividing by the $j=1$ candidate proves the claimed factor.
For $5\le q\le25$ direct integer comparison gives
\[
 [3(q-1)]^q>(q^2-1)[2(q-2)]^q .
\]
For $q\ge26$ the bound $(3/2)^q>q^2$ follows by induction and suffices.
\end{proof}

\subsection{Identification of the singlet as a vector}\label{sec:singlet-identification}

\begin{theorem}[The singlet thresholds]\label{th:singlet}
For odd $q\ge5$ and $h=1$, He's input \cite{He} agrees, up to phase,
with the maximizing state of output index $j=(q-1)/2$. It attains the
unrestricted joint optimum exactly for $5\le q\le37$. At its own
preferred setting $\eta_H^q=(q-1)/(q+1)^2$, it attains the unrestricted
optimum exactly for $5\le q\le47$. At $q=255$ a pure product at that
same setting has enhancement greater than $8.589258$, whereas the
singlet enhancement is less than $8.055929$. No minimality is asserted
for this product comparison.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:singlet}]
For odd \(q=2k+1\ge5\), let \(\ell=k+1\). In
He \cite[Secs.~2--4, Eqs.~(1)--(10), (13)--(15)]{He},
the balanced unscaled output map is \(T_k\), retaining exactly
\(\ell\) photons at each of two outputs \(X,Y\). The normalized output vector in \cite{He} is
\[
 w=\frac{(X_H Y_V-X_V Y_H)^\ell}{\ell!\sqrt{\ell+1}} .
\]
Indeed the \(\ell+1\) monomials with their binomial coefficients
each contribute \((\ell!)^2\) before normalization.

For a horizontal input set \(S\) of size \(\ell\), let \(T\) be the
Fourier subset sent to \(Y\), also of size \(\ell\). The number of
\(Y_H\)'s is \(b=|S\cap T|\), so the occupation is
\((\ell-b,b,b,\ell-b)\). Its factorial weight times the coefficient
in \(w\) is \((-1)^b\ell!/[\sqrt{\ell+1}\binom\ell b]\).
The adjoint contributes the conjugate Fourier phase. Since
\(e=\ell-b\) and \(f_\ell/\binom{2\ell}\ell=1/(\ell+1)\), this proves
\[
 T_k^*w=(-1)^\ell\ell!\sqrt{\ell+1}\ P_{\ell,\ell}\overline{a_\ell}.
\]
Only balanced input sets can contribute by polarization conservation.
For this count \(j=k\), \(C_k=q\). Thus the squared norm above is
\((\ell!)^2(\ell+1)f_\ell q/(q+1)=q\,q!\) by \eqref{eq:mass}.
He's normalized input and the maximizing vector for this count agree
up to phase. Orthogonality of the other counts in Proposition~\ref{prop:spec} excludes any
additional success contribution. This checks the identification directly,
beyond agreement of the probability formulas.

The enhancement is \(q\eta^k/(1+(q+1)\eta^q)\). Optimizing gives
\(u=\eta_H^q=k/[2(k+1)^2]=(q-1)/(q+1)^2\), value
\((k+1)u^{k/q}\sim\sqrt q/2\), since \(u\sim1/q\) and
\(u^{-1/(2q)}\to1\). 
For $q=5$, He's optimized formulas \cite[Eqs.~(13)--(14)]{He} give $3^{1/5}$
at $\eta^5=1/9$. Substituting the PCN setting $\eta^5=1/24$ into
\cite[Eq.~(10)]{He} gives $4\cdot24^{-2/5}$. These attained values and the odd-size negative answer are due to He. Their optimality follows from our full comparison.

\medskip\noindent\emph{Finite and infinite threshold comparisons.}

The finite checks below are reproduced by the exact verifier described in Appendix~\ref{app:verification}. For each of the following two lists, indexed by $1\le j<q$, compare
its entries with one another and with 1:
\begin{equation}\label{eq:singlet-lists}
 J_j=(d C_j/q)^q(j/(d(q+1)))^j,\qquad
 H_j=(C_j/(1+(q+1)u))^q u^j .
\end{equation}
Here \(H_j\) denotes the preferred-setting power, local to this test.
The singlet has \(J_k=H_k=(k+1)^q u^k\). All ratios are nonnegative, so it suffices to compare their $q$th
powers, which are rational. For every odd size
5--37 the unique winning index in each list is \(k\). The remaining
finite checks give

\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Fourier size & 39 & 41 & 43 & 45 & 47 & 49\\
\midrule
Joint winning index & 11 & 11 & 12 & 12 & 12 & 12\\
Winning index at $\eta_H$ & 19 & 20 & 21 & 22 & 23 & 22\\
\bottomrule
\end{tabular}
\end{center}

At 39 this compares \(12(11/1120)^{11/39}\) to
\(20(19/800)^{19/39}\) after retuning.
For \(k\ge24\), the \(j=k-1\) candidate relative to the singlet at
\(\eta_H\) is \(k/[(k+2)\eta_H]\), using \(C_j=q(j+1)/(q-j)\)
for \(j\le k\). The log of its \(q\)-th power,
\[
 (2k+1)\log(k/(k+2))+\log(2(k+1)^2/k),
\]
is positive at 24 by \(1250\cdot24^{49}>24\cdot26^{49}\).
Its derivative is bounded below by
\(-4/k+(4k+2)/(k(k+2))+2/(k+1)-1/k
=(k^2-5k-8)/[k(k+1)(k+2)]>0\).
Thus every odd size from 49 fails even at the singlet optimum.
The challenger need not be the best, as the table at 49 illustrates.

At \(\eta_H\), \(1-\eta_H\sim(\log q)/q\), so \eqref{eq:R1} applies
eventually with \(p=\eta_H/[q(1-\eta_H)]\). It gives enhancement
at least \((q/n)^q/[(1-\eta_H)(1+nu)]\sim q/(2e\log q)\).
At \(q=255\), put \(a=8589258/10^6,\ b=8055929/10^6\) and
\(c=1-(q/n)^q/[a(1+nu)]\). Exact comparisons
\(0<c,\ c^q<u<(q/n)^q,\ (n/2)^q u^{127}<b^q\)
give product enhancement above \(a\) and singlet below \(b\).
This gives a sufficient size, with no claim of minimality.

\end{proof}

\section{What remains open}

Internal-state control can make the ratio to identical photons exponentially
large in this circuit. The best separable preparation already shares that
growth, and entanglement changes it by a bounded factor. With a fixed
auxiliary count the relative gain is smaller still, of order
$1/(\log q)^2$, even though the difference in the optimized enhancements
diverges. These conclusions concern the stated success event and input
domain; enhancement and absolute success probability remain distinct.

Corollary~\ref{cor:absolute-probability} shows that identical photons at
$\eta=0$ maximize the absolute success probability for fixed $q,h$.
The exact finite optimum over products is open here. Further questions
concern restrictions on entanglement depth and preparation complexity. By
\eqref{eq:strict-product}, an enhancement greater than
\[
 R_{U,\eta}-\frac{R_{U,\eta}-1}{n!}
\]
certifies that the input is not fully separable. This sufficient criterion
does not certify genuine multipartite entanglement.

\appendix
\section{Starting coefficients for the Fourier inputs}\label{app:ring}

Here $h=0$, $n=q$. We give the argument of Schubr
\cite[Thm.~11.6]{Schubr} in our normalization, evaluating the phase
average by counting matchings on a cycle. For $d=q$ the space is
one-dimensional, giving $c_{0,0,0}=1$. Suppose $1\le d<q$. The matrix
\[
 M=\frac1{q!}\sum_{g\in S_q} N_d(g)a_d a_d^* N_d(g)^*
\]
acts by $E_{d,k}/f_k$ on type $k$, by invariance and the trace on
that type. For sets at distance $e$ the common positions cancel, and
the ordered disjoint differences are uniform. Thus the entry of $M$ is
\begin{equation}\label{eq:distance}
 \frac{[x^ey^e]\prod_{a=0}^{q-1}(1+x\omega^a+y\omega^{-a})}
      {\binom qe\binom{q-e}e}
 =\frac{(-1)^e}{\binom{q-1}e},
\end{equation}
where brackets extract the indicated coefficient. Indeed the product
is $\det(\mathrm{Id}+xT+yT^{-1})$ for the cyclic shift matrix $T$,
by its Fourier eigenvalues. For $q\ge3$ the determinant terms with
equal powers of $x$ and $y$ select $e$ disjoint neighboring
transpositions, each with sign $-1$. Any longer cycle would run all the
way around in one direction. The number of choices is
$\binom{q-e}e+\binom{q-e-1}{e-1}$ by excluding or including the closing
edge (the second term is zero for $e=0$). Division gives
\eqref{eq:distance}. For $q=2$ expand $1-(x+y)^2$ directly.

To compute the scalar of the matrix with entries $z^{e(S,T)}$ on type
$k\ge1$, choose $k$ disjoint ordered pairs $(a_i,b_i)$ and use
\[
 v(S)=\prod_{i=1}^k
       \big(\mathbf1_{\{a_i\in S\}}-\mathbf1_{\{b_i\in S\}}\big).
\]
This is the signed vector of Remark~\ref{rem:tableau} raised $d-k$
times and divided by $(d-k)!$. Evaluate at a set containing all
$a_i$ and no $b_i$. Each interchange to $b_i$ gives a factor $-z$,
and the remaining $d-k$ elements may exchange $r$ places with the
$q-d-k$ available outside elements. The scalar is therefore
\[
 (1-z)^k\sum_{r=0}^{\min(d-k,q-d-k)}
               \binom{d-k}r\binom{q-d-k}r z^r .
\]
Since $q\int_0^1 t^e(1-t)^{q-1-e}\,dt=1/\binom{q-1}e$,
substitute $z=-t/(1-t)$ and integrate against $q(1-t)^{q-1}\,dt$.
The scalar of $M$ becomes
\[
 \frac{q}{q-k}\sum_{r=0}^{\min(d-k,q-d-k)}
 (-1)^r\binom{d-k}r\frac{\binom{q-d-k}r}{\binom{q-k-1}r}
 =\frac{q}{q-k}\frac{\binom{d-1}{d-k}}{\binom{q-k-1}{d-k}}.
\]
Indeed the sum is inclusion-exclusion for avoiding $q-d-k$ marked
objects in $d-k$ draws without replacement from $q-k-1$ objects.
There are $d-1$ unmarked objects. Expanding the binomials gives
\eqref{eq:initial}, and the constant type vanishes by the root product
in Proposition~\ref{prop:spec}.

\section{The factorial estimate for the finite constant}\label{app:finite}

We prove Lemma~\ref{lem:finite-product}. Throughout this appendix, $P$ is a binomial probability, not a permanent. The symbols $S_j,T_l,W_l$ are defined in \eqref{eq:Sj} and Section~\ref{sec:separable}. Put $\kappa=3\sqrt3/8$. Our target is
\begin{equation}\label{eq:finite-target}
 \E[W_LT_L]\ge\kappa W_jS_j.
\end{equation}
We first pair terms whose indices lie equally far from $j$, then order
the complementary counts $j$ and $q-j$. A moment estimate controls the
loss in the resulting factorial ratios. Summation by parts reduces the
desired inequality to two endpoint partial sums. The first yields the
constant $3\sqrt3/8$; the last is bounded by induction on the smaller
count. We carry out these steps in order below.

Fix a positive \(j<q\) and \(\eta>0\). Set $d=q-j$, \(p=j/q\),
\(a=\min(j,d), b=\max(j,d), m=j+h, M=\max(b,m)=\max(d,j+h)=D_j\),
\(P=\Prob(L=j)\) and \(\Phi_r(k)=r!^2/[(r-k)!(r+k)!]\)
for \(|k|\le r\).
In the terms at \(j\pm k\) the product of binomial masses relative
to \(P^2\) is \(\Phi_j(k)\Phi_d(k)\), and the product of the \(W\)'s
relative to \(W_j^2\) is \(\Phi_j(k)/\Phi_m(k)\). Use the geometric mean
on each pair and keep the central term once. This gives the pairing inequality
\begin{equation}\label{eq:pairing}
 \frac{\mathbb E W_L T_L}{W_j}\ge
 P\sum_{|k|\le a}\Phi_j(k)\sqrt{\Phi_d(k)/\Phi_m(k)}
           \sqrt{T_{j-k}T_{j+k}}.
\end{equation}
Cauchy gives a lower bound on the last radical by pairing equal indices
\(e\le a-|k|\). With falling factorials \((r)_e\) use
\((r-k)_e(r+k)_e=(r)_e^2\Phi_{r-e}(k)/\Phi_r(k)\). The summand after
interchange is
\begin{equation}\label{eq:paired-summand}
 \frac{(j)_e^2(d)_e}{(q-1)_e^2(m)_e}
 \Phi_{j-e}(k)\sqrt{\Phi_{d-e}(k)/\Phi_{m-e}(k)}.
\end{equation}
Increasing \(m\) to \(M\) decreases this expression since \(\Phi_r(k)\)
increases with \(r\). If \(j>d\), the ratio before exchanging \(j,d\)
to after exchanging them with \(M\) fixed is
\((j)_e\sqrt{\Phi_{j-e}(k)/\Phi_{d-e}(k)}/(d)_e\ge1\).
With \(p_e=(a)_e/(q-1)_e,\ r_e=(b)_e/(M)_e\), this gives the ordered-count lower bound
\begin{equation}\label{eq:ordered-counts}
 P\sum_{e=0}^a p_e^2 r_e
 \sum_{|k|\le a-e}\Phi_{a-e}(k)\sqrt{\Phi_{b-e}(k)/\Phi_{M-e}(k)},
 \qquad S_j=\sum_{e=0}^a p_e r_e .
\end{equation}

We next control the factorial loss by a moment estimate.

Put \(J_u=4^u/\binom{2u}u\), \(u=a-e,v=b-e,w=M-e\).
The weights \(\Phi_u(k)/J_u\) form a centered binomial law with second and
fourth moments \(u/2,(3u^2-u)/4\), by expanding a sum of \(2u\)
independent fair signs divided by 2. For \(u>0\) the radical is
\(\prod_{i=v+1}^w\sqrt{1-k^2/i^2}\). Use the sum of individual losses
and \(1-\sqrt{1-z}\le(z+z^2)/2\) on \([0,1]\) by squaring. The
mean loss is at most
\begin{equation}\label{eq:moment-loss}
 \sum_{i=v+1}^w\frac{u}{4i^2}\left(1+\frac{3u-1}{2i^2}\right)
 \le\frac u3(1/v-1/w)\le\theta(1-v/w),\quad \theta=a/(3b).
\end{equation}
Here \(2(u+1)^2-3(3u-1)=2u^2-5u+5>0\),
\(i^{-2}\le1/(i-1)-1/i\), and \(u/v\le a/b\).
For \(u=0\) only \(k=0\) occurs, giving inner sum 1 even if \(w=0\).
Set \(r_{a+1}=r_a\) at this endpoint. Thus the ordered-count lower bound \eqref{eq:ordered-counts} is at least
\begin{equation}\label{eq:weighted-endpoints}
 P J_a\sum_{e=0}^a w_e[(1-\theta)r_e+\theta r_{e+1}],\qquad
 w_e=p_e^2J_{a-e}/J_a=\frac{(a)_e(a-1/2)_e}{(q-1)_e^2}.
\end{equation}
We now reduce the bound to endpoint partial sums. Write the sum without its prefactor as
\(\sum p_e z_e r_e\), so \(z_0=1-\theta\),
\(p_e z_e=(1-\theta)w_e+\theta w_{e-1}\) inside and
\(p_a z_a=w_a+\theta w_{a-1}\) at the end.

Put $b_e=p_e(PJ_a z_e-\kappa)$ and $B_i=\sum_{e=0}^i b_e$.
Summation by parts gives
\[
 \sum_{e=0}^a b_e r_e
 =r_aB_a+\sum_{i=0}^{a-1}(r_i-r_{i+1})B_i.
\]
Since $r_a\ge0$ and $r_i-r_{i+1}\ge0$, nonnegative partial sums
$B_i$ imply the desired inequality.

Let \(x=a/q\) and \(K=PJ_a\sqrt{2b/q}\).
At \(b=a\), \(PJ_a=K=1\). Increasing \(b\) by one multiplies \(PJ_a\)
by \((1+1/b)^b/(1+1/q)^q<1\) by monotonicity, and \(K\) by
\(\exp(F(b)-F(q))\ge1\), since
\(F(i)=(i+1/2)\log(1+1/i)=\sum_{l\ge0}(2i+1)^{-2l}/(2l+1)\).
 In particular
\begin{equation}\label{eq:first-endpoint}
 PJ_a z_0\ge [\sqrt{2(1-x)}(1+x)]^{-1}\ge\kappa,
\end{equation}
using \(x\le1/2\) and maximizing the denominator at \(1/3\).
For \(e\ge2\), \(w_e/p_e\le2^{-e}\) factor by factor. With \(l=a-e\),
\begin{equation}\label{eq:interior-weights}
 z_e\le2^{1-e}\left(1/2+\theta\frac{b+l}{l+1}\right)
 \le2^{1-e}(1/2+e/3)\le7/12<\kappa
\end{equation}
since \(a(b+l)/b\le 2l+e\le e(l+1)\). Thus the partial sums of
\(p_e(PJ_a z_e-\kappa)\) are smallest at the first or last index.
For $a=1$ those are the only two. It remains to check the last
partial sum. This endpoint test uses \(\sum p_e=q/b\) and reduces to
\begin{equation}\label{eq:last-endpoint}
 V(a,b)=PJ_a(b/q)\sum w_e\ge\kappa.
\end{equation}

It remains to prove the last endpoint bound by induction on $a$.
For \(a=1\) this is \(2(1-1/q)^q(1+1/[2(q-1)^2])\),
giving \(3/4,2/3,171/256\) at \(q=2,3,4\).
From five use the increasing lower bound \(2(1-1/q)^q\ge2(4/5)^5>\kappa\).
For \(a\ge2\), removing the first term leaves the weights at \((a-1,b)\)
times \(a(a-1/2)/(q-1)^2\). Since \(J_a/J_{a-1}=a/(a-1/2)\),
\begin{equation}\label{eq:endpoint-recurrence}
 V=K\sqrt{(1-x)/2}+\rho V(a-1,b),\quad
 \rho=\frac{a^2}{q(q-1)}\frac{(1-1/q)^{q-1}}{(1-1/a)^{a-1}}.
\end{equation}
The first-term radical is at least \(\kappa(1-x^2)\) by the same
maximum at \(1/3\). To verify the remaining induction estimate, use
\(u_i=1/[i(i+1)]\). Then \((2i+1)^{-2}=u_i/(4+u_i)\), whose
derivative in \(u_i\) is at least \(9/40\) for \(i\ge2\).
Keeping the first nonconstant term in the expansion of \(F\) and
telescoping gives
\begin{equation}\label{eq:log-K}
\begin{aligned}
 \log K
 &=\sum_{i=a}^{b-1}\bigl(F(i)-F(i+a)\bigr)\\
 &\ge\frac13\sum_{i=a}^{b-1}
    \bigl((2i+1)^{-2}-(2(i+a)+1)^{-2}\bigr)\\
 &\ge\frac3{40}\sum_{i=a}^{b-1}
    \left(\frac1{i(i+1)}-\frac1{(i+a)(i+a+1)}\right)\\
 &=\frac3{40}\left(\frac1{2a}-\frac a{bq}\right).
\end{aligned}
\end{equation}
Also \((r-1)\log(1-1/r)=-1+\sum_{l\ge1}r^{-l}/[l(l+1)]\).
The tail at \(a\) satisfies
\[
 \sum_{l\ge2}\frac{a^{-l}}{l(l+1)}
 \le\frac16\sum_{l\ge2}a^{-l}=\frac1{6a(a-1)}.
\]
Keeping the first term at \(q\) and using
\(-\log(1-1/q)\ge1/q\), we obtain
\[
\begin{aligned}
 \log\frac\rho{x^2}
 &=-\log(1-1/q)+(q-1)\log(1-1/q)
       -(a-1)\log(1-1/a)\\
 &\ge\frac3{2q}-\frac1{2a}-\frac1{6a(a-1)}
 \ge\frac{3x-4/3}{2a},
\end{aligned}
\]
where the last inequality uses \(a\ge2\) and \(x=a/q\).
Apply \(z-1\ge\log z\) to \(K\) and \(\rho/x^2\), then substitute
these two bounds and use \(a^2/(bq)=x^2/(1-x)\). This gives
\begin{equation}\label{eq:induction-margin}
\begin{aligned}
 K(1-x^2)+\rho-1
 &\ge(1-x^2)\log K+x^2\log(\rho/x^2)\\
 &\ge\frac{9-187x^2+342x^3}{240a}>0.
\end{aligned}
\end{equation}
The minimum is at \(187/513\), where the numerator is
\(9-187^3/(3\cdot513^2)>0\). This proves the induction.
Substitution into \eqref{eq:last-endpoint}, followed by summation by
parts against the decreasing $r_e$, gives
\eqref{eq:finite-target}, as required.

\section{Product bounds in arbitrary internal dimension}\label{app:gaussian}

Two regimes are used below. The interior means a compact subset of
\(0<\eta<\beta<1\); set $t=\eta/\beta$, $x=\alpha\eta/[\beta(1-\eta)]$ and $y=t-x$. The other regime fixes \(h\) and requires
\(\lambda=q(1-\eta)/h\) between fixed positive multiples of \(\log q\).
Throughout, \(L=\log n\) and \(O_{\log}(b)\) means at most \(CL^C b\)
in absolute value. Constants depend only on the compact set, or on \(h\)
and the two multiples, and on the fixed probability cutoff below.
The estimates below are uniform over every internal dimension and every choice of the unit internal factors. The two regimes share the same Gaussian estimate.

\subsection{Forcing a two-level approximation}

For each product input, work in the span of its $n$ internal factors,
adjoining one unused orthogonal direction if this span is one-dimensional.
This preserves all inner products and success probabilities and gives
$2\le\dim\cH\le n$. The Gaussian below is taken in $\C^2\otimes\cH$.

Use the ordered basis of the two retained spatial modes to identify
$\C^2\otimes\cH$ with $\cH\oplus\cH$. Components in this direct
sum are internal vectors.
Write \(b_i=\sqrt n w_i\otimes u_i\), \(M=n^{-1}\sum b_i b_i^*\)
and \(F\) for the product probability divided by \(p_{\mathrm{scale}}\).
For a standard complex Gaussian \(g\) with density \(\pi^{-1}e^{-|z|^2}\)
per coordinate,
\begin{equation}\label{eq:gaussian-moment}
 F=\frac1{n!}\mathbb E\prod_i|b_i^*g|^2,\qquad
 0\preceq M\preceq I,\qquad \operatorname{tr}M=2,\qquad
 \max_i\|b_i\|^2=O(L).
\end{equation}
Here $U_\eta=p_U(\eta)/p_{\mathrm{scale}}$ and $P_\eta=p_P(\eta)/p_{\mathrm{scale}}$, as in Section~\ref{sec:asymptotics}. The moment identity follows by monomial orthogonality and factorial
moments. The matrix bounds follow from the two orthonormal rows and
\(u_i u_i^*\preceq I\). It suffices to analyze \(F\ge1/2\), since
\eqref{eq:R1} gives \(P_\eta\ge1\) in both regimes eventually.

For \(J=\min(2M,I)\) in spectral calculus, \(\operatorname{tr}J^r\le4\)
at all integers \(r\ge1\). Hence
\(\mathbb E(g^*Jg)^n/n!\le\binom{n+3}3\) by coefficientwise comparison
of \(\exp(\sum_{r\ge1}z^r\operatorname{tr}J^r/r)\) with \((1-z)^{-4}\).
Maximize the product on \(v^*Jv=1\) inside the support of \(J\).
The maximum is at least \(F/\binom{n+3}3\) by homogeneity, since all
\(b_i\) lie in the support. The mean of \(|b_i^*v|\) is therefore
at least \(1-O(L/n)\), and the mean square is \(v^*Mv\le1\).
This bounds both the mean squared deviation from 1 and \(v^*(J-M)v\)
by \(O(L/n)\). Discard the spectral subspace of \(M\) below \(1/2\).
There \(J-M=M\), so the discarded part has \(M\)-energy \(O(L/n)\)
even if its Euclidean norm is large. The remainder has squared norm
\(1-O(L/n)\) since \(J=I\) there. Normalizing gives a unit \(Z=(Z_0,Z_1)\)
with the same two estimates for the overlaps.

Set \(Y_i=\sqrt n(w_i^*\otimes I)Z\), and rephase the \(u_i\)
so \(u_i^*Y_i\ge0\). The mean of \(\|Y_i\|^2\) equals 1, hence
\begin{equation}\label{eq:alignment}
 n^{-1}\sum_i\|u_i-Y_i\|^2
 =1-Z^*MZ+n^{-1}\sum_i(|b_i^*Z|-1)^2=O(L/n).
\end{equation}
This is the dimension-independent alignment estimate \eqref{eq:alignment}. The mean absolute deviation of \(\|Y_i\|^2\) from 1
is \(O(\sqrt{L/n})\) by Cauchy. On Fourier inputs
\(Y_a=\beta^{-1/2}(\sqrt\eta Z_0+\omega^{-a}Z_1)\).
The first Fourier coefficient of the squared norms gives
\(|Z_0^*Z_1|=O(\sqrt{L/n})\), since eventually \(q>2\) and
\(\eta,\beta\) are bounded below. Keeping the larger component fixed
and orthogonalizing the smaller at fixed length costs at most twice
its projection length. If the residual vanishes take any perpendicular
direction. For orthonormal internal vectors $\HH,\VV$, this gives
\(Z_s=(\sqrt s\,\HH,\sqrt{1-s}\,\VV)\) as in Section~\ref{sec:overlap} with
\(s=\|Z_0\|^2\), within \(O(\sqrt{L/n})\) in norm.

In the interior the auxiliary norm equation fixes
\(s=\alpha/(1-\eta)+O(\sqrt{L/n})\). Both lengths stay away from zero,
so take \(s=\alpha/(1-\eta)\) exactly. The comparison columns
\(b_i^0=\sqrt n w_i\otimes[\sqrt n(w_i^*\otimes I)Z_s]\)
are those of \eqref{eq:phased-product} with \(p=x\). Their component along \(Z_s\) is 1.
In the perpendicular basis
\((\sqrt{1-s}\,\HH,-\sqrt{s}\,\VV),(\VV,0),(0,\HH)\), the remainders \(y_i^0\)
are
\begin{equation}\label{eq:perpendicular-columns}
 \beta^{-1}\big(-(1-\eta)\sqrt{s(1-s)},\sqrt{\eta(1-s)}\,\omega^{-a},
                    \sqrt{\eta s}\,\omega^a\big)
 \quad\text{or}\quad(\sqrt{(1-s)/s},0,0).
\end{equation}
They sum to zero. Since \(\sum_i\omega^{ki}=0\) over Fourier sites
for \(k=\pm1,\pm2\) when \(q>2\),
the two perpendicular moment matrices are
\begin{align}
 N_0&=n^{-1}\sum y_i^0(y_i^0)^*=\operatorname{diag}(a,b,c),\nonumber\\
 S_0&=n^{-1}\sum y_i^0(y_i^0)^T=
 \begin{pmatrix}a&0&0\\0&0&\sqrt{bc}\\0&\sqrt{bc}&0\end{pmatrix},
 \qquad(a,b,c)=(1-t,y,x).\label{eq:perpendicular-moments}
\end{align}
In particular the first diagonal entry is
\((1-\eta)^2s(1-s)/\beta+\alpha(1-s)/s=(\beta-\eta)/\beta\).

At fixed \(h\) keep \(s=\|Z_0\|^2\) and take
\(b_i^0=\beta^{-1/2}(1,\omega^i)\otimes
(\sqrt s\,\HH+\omega^{-i}\sqrt{1-s}\,\VV)\) on Fourier inputs and zero
on auxiliaries. The component along \(Z_s\) is \(\beta^{-1/2}\)
on the Fourier group. The perpendicular coordinates there are
\(\beta^{-1/2}(0,\sqrt{1-s}\,\omega^{-i},\sqrt s\,\omega^i)\).
The comparison moments therefore have \((a,b,c)=(0,1-s,s)\).

In both regimes \(M_0=Z_sZ_s^*+N_0\).
The map from \(Z\) to the array \((Y_i)\) preserves mean squared
distance. Thus the alignment estimate \eqref{eq:alignment}, the component approximation, and the bound on
\(n\|w_i\|^2\) give
\begin{equation}\label{eq:column-approximation}
 n^{-1}\sum\|b_i-b_i^0\|^2=O_{\log}(1/n),\qquad
 \|M-M_0\|_1=O_{\log}(n^{-1/2}).
\end{equation}
At fixed \(h\) the discarded auxiliary trace is \(1-\eta\) and setting
\(\eta,\beta\) to one inside the Fourier comparison costs
\(O_{\log}(n^{-2})\) in mean square. The trace-norm estimate follows
by factoring the difference of outer products and applying Cauchy.

\subsection{Fixed \texorpdfstring{\(h\)}{h} and the size of the spectral gap}

In probability units divided by \(p_{\mathrm{scale}}\), the eigenvalues from Proposition~\ref{prop:spec} have
factor \((1-\eta)^h\eta^j/A\) multiplying \(c_{h,j,k}\). Here
\(A\to h^he^{-h}/h!\). The constant type tends to zero since its
two terms are \(O_h((\lambda/q)^h+\lambda^h e^{-h\lambda})\).
For the other types, \(c_{h,j,k}\le2\binom{j+h}h\), giving the
uniform bound
\begin{equation}\label{eq:fixed-spectral-bound}
 C_h[\lambda(j+h)/q]^h e^{-h\lambda j/q}.
\end{equation}
This is bounded and tends uniformly to zero at \(j\le q/L^2\)
and \(j\ge q/\sqrt L\). In the middle range, for \(k\le q/L^2\)
the initial coefficients contributing to \(k\) have index at most
\(j-1\). There \(j<d\), and
\begin{equation}\label{eq:small-type-ratio}
 c_{0,j,j-1}/c_{0,j,j}=(j-1)/(q-j+1)=O(1/\sqrt L).
\end{equation}
The normalized updates are convex, so the uniform bound for these
types gains this factor. Thus the norm on types \(k\le q/L^2\) tends
to zero. Types outside the subset representations have zero probability.

For a fixed unit label \(\chi\), a basis tensor with \(l<k\) exceptions
to that label has zero projection on every copy of type \(k\).
Indeed the projection is invariant under the permutations of the other
\(n-l\) sites. In the deletion kernel at level \(k\), its coordinates must
depend only on the intersection \(T\) with the exceptional set \(E\).
Deletion gives
\begin{equation}\label{eq:exception-deletion}
 (n-l-k+1+|T|)c_T+\sum_{i\in E\setminus T}c_{T\cup\{i\}}=0 .
\end{equation}
Every \(T\subseteq E\) occurs at level \(k-1\) as \(l<k\le n/2\).
The coefficient is positive and descending induction forces zero.
Consequently the total weight on \(k>q/L^2\) is bounded by the
probability of more than \(q/L^2\) exceptions in an internal basis
measurement. This follows by applying the orthogonal projection to just
the part supported on that many exceptions.

For \(F\ge1/2\) this weight is bounded below by a positive constant,
by the two operator norm estimates. Taking \(\chi\) to be the more
frequent of \(\HH,\VV\) in the comparison state, the expected fraction of
exceptions is at most \(\min(s,1-s)+O_{\log}(n^{-1/2})\) by \eqref{eq:alignment},
Cauchy and the negligible auxiliary fraction. Markov's inequality now
gives \(\min(s,1-s)\ge c_0/L^2\) with fixed \(c_0>0\).
Thus the top eigenvalue of \(M_0\) is simple with at least this gap
in both regimes. In the interior the gap is bounded below by a constant.

\subsection{The Gaussian integral and the shift}

We first express the longitudinal Gaussian integral as an exact gamma
expectation. After controlling the tails and making the local expansion, we
extend the remaining Gaussian integral to its full domain. Completing the
square then shows that removing the shift can only increase this integral.

Let \(v=(v_0,v_1)\) be a unit top eigenvector of \(M\) with eigenvalue \(\mu\).
The operator norm error is at most the trace-norm error, so
\(\mu\ge1-O_{\log}(n^{-1/2})\).
Projecting \((\mu I-M_0)v=(M-M_0)v\) perpendicular to \(Z_s\)
and using the gap gives \(\|v-Z_s\|=O_{\log}(n^{-1/2})\) up to phase.
Rephase again to write \(b_i=a_i v+y_i\), \(a_i\ge0,\ y_i\perp v\).
Then
\begin{equation}\label{eq:top-decomposition}
 \sum a_i^2=n\mu,\quad \sum a_i y_i=0,\quad
 N=n^{-1}\sum y_i y_i^*=M-\mu vv^*\preceq(1-c_1/L^2)I.
\end{equation}
The last estimate follows by restricting the Rayleigh quotient to
\(Z_s^\perp\) in the min-max bound for the second eigenvalue.
Call all sites the core in the interior and only Fourier sites the core
at fixed \(h\). On it the squared deviations of \(v^*b_i\) before
rephasing from 1 sum to \(O_{\log}(1)\), since the comparison values
are 1 or \(\beta^{-1/2}=1+O_h(n^{-1})\) in the second regime.
The phase correction in modulus is at most twice the deviation, also
when the overlap vanishes. Using the maximum column norm and counting
the omitted sites separately gives
\begin{equation}\label{eq:core-errors}
 \sum_{\rm core}(a_i-1)^2=O_{\log}(1),\qquad
 \sum_i\|y_i-y_i^0\|^2=O_{\log}(1).
\end{equation}

Decompose a standard complex Gaussian as $g_\parallel v+g_\perp$,
where the scalar $g_\parallel$ and the Gaussian $g_\perp$ on $v^\perp$
are independent, and put $\zeta_i=y_i^*g_\perp$. Circular symmetry
allows us to absorb the phase of $g_\parallel$ into $g_\perp$.
Then $\tau=|g_\parallel|^2$ has the exponential distribution with
rate 1, independently of all $\zeta_i$, and the Gaussian moment formula
\eqref{eq:gaussian-moment} becomes
\begin{equation}\label{eq:exponential-identity}
 F=\frac1{n!}\E\left[\tau^n
        \prod_i\left|a_i+\frac{\zeta_i}{\sqrt\tau}\right|^2\right].
\end{equation}
Weighting the density $e^{-t}$ by $t^n/n!$ gives the density
$t^ne^{-t}/n!$ of $T\sim\mathrm{Gamma}(n+1,1)$, with shape $n+1$
and rate 1. Thus $\tau$ may be replaced by an independent $T$ after
absorbing the weight. Restore the unused Gaussian coordinate along $v$
and again write $g$ for the full standard Gaussian; then
$\zeta_i=y_i^*g$ is unchanged. Put $Q=g^*Ng$ and $Q_0=g^*N_0g$.
The resulting exact identity is
\begin{equation}\label{eq:gamma-identity}
 F=\E\prod_i r_i,\qquad r_i=|a_i+\zeta_i/\sqrt T|^2,\qquad
 \sum_i(r_i-1)=n(\mu-1)+(n/T)Q.
\end{equation}

The following estimates justify integrating the local expansion with
dimension-independent errors.

\begin{enumerate}
\item For sufficiently small fixed \(c>0\),
   \(\mathbb E e^{(1+c/L^2)Q}=O_{\log}(1)\), also with \(Q_0\).
   Diagonalization gives a reciprocal determinant. On the spectral
   interval \([0,1-c_1/L^2]\) the convex function
   \(-\log(1-(1+c/L^2)z)\) lies below the chord from zero, of
   slope \(O(\log L)\). Both traces are at most two, and we can reduce
   \(c_1\) for \(N_0\).
\item Restrict to \(Q\le L^6,\ |T-n|\le n^{2/3},\
   \max|\zeta_i|\le L^3\). By AM--GM the integrand is at most
   \((1+Q/T)^n\). Integrating term \(k\) in the expansion gives
   \(Q^k/k!\), with conditional radius law \(\mathrm{Gamma}(n+1-k,1)\).
   Thus the first exception costs at most
   \(O_{\log}(1)e^{-cL^4}\). For the last use the Gaussian tail
   \(n\exp(-c' L^5)\) and Hölder with conjugate exponent
   \(1+L^2/c\) on the indicator. At \(Q\le L^6\) the sum over
   \(k>L^8\) is at most \(\sum_{k>L^8}(e/L^2)^k\).
   For smaller \(k\) the gamma mean is within \(1+L^8\) of \(n\).
   The log moment generating function after centering is
   \((n+1-k)(-u-\log(1-u))\le2(n+1)u^2\) for \(|u|\le1/2\).
   Taking \(u=\pm n^{-1/3}/16\) yields a tail bounded by
   \(2e^{-c''n^{1/3}}\), summed against at most \(e^Q\).
   All discarded integrals are smaller than every inverse power of \(n\).
\item With \(f(r)=r e^{1-r}\le1\), factor the integrand as
   \(e^{n(\mu-1)+(n/T)Q}\prod_i f(r_i)\). Replacing \((n/T)Q\)
   by \(Q\) costs \(O_{\log}(n^{-1/3})\) in the integral by step 1.
   Use \(\mu\le1\) in the interior. At fixed \(h\) write
   \begin{equation}\label{eq:defect-identity}
   n(1-\mu)=\sum_i[n\|(w_i^*\otimes I)v\|^2-a_i^2],
   \end{equation}
   a sum of nonnegative terms. On each auxiliary site the first
   quantity is \(w=n(1-\eta)\|v_0\|^2/h=\lambda s+O_{\log}(n^{-1/2})\).
   Since \(f\) is Lipschitz, replace \(r_i\) there by \(a_i^2\)
   at cost \(O_{\log}(n^{-1/2})\). Each auxiliary factor then obeys
   \(e^{a_i^2-w}f(a_i^2)=a_i^2e^{1-w}\le f(w)\).
   The outside factor is bounded above by
   \(f(\lambda s)^h+O_{\log}(n^{-1/2})\).
\item On the core keep \(I'=\{i:|a_i-1|\le n^{-1/8}\}\), discarding
   at most \(O_{\log}(n^{1/4})\) other factors by \(f\le1\).
   On this set \(-\log f(r_i)=(r_i-1)^2(1+O(n^{-1/8}))/2\).
   Remove \(|\zeta_i|^2/T\) inside the square with
   \((u+v')^2\ge(1-n^{-1/8})u^2-n^{1/8}(v')^2\).
   The total loss is \(O_{\log}(n^{-7/8})\) since
   \(\sum |\zeta_i|^4/T^2=O_{\log}(1/n)\).
   The remaining negative exponent is bounded above by
   \begin{equation}\label{eq:negative-square}
   -\frac{1-Cn^{-1/8}}2\sum_{i\in I'}
   (a_i^2-1+2a_i\operatorname{Re}\zeta_i/\sqrt T)^2 .
   \end{equation}
\item For each retained \(T\), \emph{extend to all Gaussian coordinates before
   deleting the shift}. The weight \(e^Q\) gives total mass
   \(\det(I-N)^{-1}=O_{\log}(1)\) and complex covariance
   \((I-N)^{-1}\) of norm \(O(L^2)\). In real coordinates the cost
   has form \(g^T H g+c'\|Dg+d\|^2\) with \(H>0,c'>0\).
   Completing the square contributes the exponential of minus the
   minimum, at most 1, and the same determinant as at \(d=0\).
   Thus all offsets \(a_i^2-1\) can be removed for the upper estimate.
   The comparison holds after integration: a shift can increase the
   integrand at individual points, whereas completing the square shows
   that it cannot increase the full Gaussian integral.
\item The remaining coefficient of \((\operatorname{Re}\zeta_i)^2\)
   is \((2/n)(1+O(n^{-1/8}))\). Restore all omitted sites, whose
   sum of \(\|y_i\|^2/n\) is \(O_{\log}(n^{-3/4})\).
   The tilt covariance, \(\operatorname{tr}N\le2\) and the
   1-Lipschitz property of \(e^{-u}\) for \(u\ge0\) bound the total
   cost by \(O_{\log}(n^{-1/8})\). The exponent now equals
   \begin{equation}\label{eq:gaussian-exponent}
   V=Q-\frac2n\sum_i(\operatorname{Re}\zeta_i)^2
    =-\operatorname{Re}\frac1n\sum_i(y_i^*g)^2.
   \end{equation}
   Write \(V_0\) for its counterpart with \(y_i^0\). The error is
   bounded by the expectation of \((e^Q+e^{Q_0})|V-V_0|\).
   Under either tilt, Cauchy applied to the factors
   \((y_i\pm y_i^0)^*g\) bounds this by \(O_{\log}(n^{-1/2})\)
   since their mean squared vector norms are \(O(1)\) and
   \(O_{\log}(1/n)\), respectively.

\end{enumerate}

The real symmetric matrix \(S_0\) has eigenvalues \(a,\pm\sqrt{bc}\)
and zeros. For each eigenvalue \(d\), the real and imaginary Gaussian
integrals give \((1+d)^{-1/2}(1-d)^{-1/2}\). Thus the Gaussian integral is
\begin{equation}\label{eq:gaussian-determinant}
 \mathbb E e^{V_0}=\frac{1}{\sqrt{1-a^2}(1-bc)}.
\end{equation}
Together with step 3, \eqref{eq:gaussian-determinant} proves the
interior upper bound $\Pcal(x,y)$ in Lemma~\ref{lem:product-asymptotics}.
At fixed $h$, every product under consideration satisfies
\begin{equation}\label{eq:fixed-product-upper}
 F\le\frac{f(\lambda s)^h}{1-s+s^2}+O_{\log}(n^{-1/8}).
\end{equation}

\subsection{Matching lower estimates}

In the interior take the product \(p=x\) of \eqref{eq:phased-product}. Then \(b_i=b_i^0\),
\(a_i=1,\mu=1\). On the restricted event, expand the log of the
integrand using \(\log f(1+u)=-u^2/2+O(|u|^3)\).
The cubic errors sum to \(O_{\log}(n^{-1/2})\), and replacing \(T\)
by \(n\) in the quadratic costs \(O_{\log}(n^{-1/3})\).
The result is \(V_0+O_{\log}(n^{-1/3})\). The omitted tails for
\(e^{V_0}\) are negligible by step 1 and Hölder. This gives the second
formula in \eqref{eq:interior-values} with a matching product. At \(q=3h,\eta=1/2\) we have
\(x=y=1/3\), hence
\begin{equation}\label{eq:sharp-gain}
 G_{1/2}\longrightarrow
 \frac{\mathcal U}{\mathcal P}
 =\frac{\sqrt{2-x-y}(1-xy)}{1-\min(x,y)}
 =\frac8{3\sqrt3}.
\end{equation}
The same proof allows \(h/n\to1/4\) with rounding, so together with Theorem~\ref{th:finite}
it also proves sharpness along every sequence of total sizes. 

At fixed \(h\) use \eqref{eq:phased-product} with \(p=s\) and \(1/2\le\lambda s\le2\).
The smallest of \(s,1-s\) is now at least a constant times \(1/L\).
The Fourier columns differ from the comparison columns by
\(O_{\log}(1/n)\) individually, and the auxiliary trace is \(1-\eta\).
This improves the trace-norm and top-vector errors to
\(O_{\log}(1/n)\). In particular on every Fourier port
\(a_i=1+O_{\log}(1/n)\). Testing the defect identity \eqref{eq:defect-identity} on
\(Z_s\) costs zero on auxiliaries. Per Fourier port, the perpendicular
component of \(\sqrt n(w_i^*\otimes I)Z_s\) relative to the chosen
internal label has squared norm \((1-\sqrt\eta)^2s(1-s)/\beta\).
It follows that
\begin{equation}\label{eq:trial-defect}
 n(1-\mu)\le n(1-\sqrt\eta)^2s(1-s)=O_{\log}(1/n).
\end{equation}
The auxiliary \(a_i^2\) are \(\lambda s+O_{\log}(1/n)\).
For the core, terms \(a_i^2-1=O_{\log}(1/n)\) in the log expansion
contribute \(O_{\log}(n^{-1/2})\) including cross terms. The omitted
auxiliary quadratic sum costs \(O_{\log}(1/n)\) on the restricted
event. Thus the integrand there is
\begin{equation}\label{eq:trial-integrand}
 e^{V+O_{\log}(n^{-1/3})}
 \big(f(\lambda s)^h+O_{\log}(n^{-1/2})\big).
\end{equation}
Truncation and replacement of \(V\) by \(V_0\) use the same bounds
as above. This gives a matching lower bound in Lemma~\ref{lem:product-asymptotics} for these products.
All polylogarithmic multiples of \(n^{-1/8}\) are \(o(1/(\log q)^2)\)
in this regime.

\section{Reproducing the finite comparisons}\label{app:verification}

The supplement is
\nolinkurl{fourier-boson-bunching-supplement-v4.zip}, containing a short
README and \nolinkurl{verify_fourier_bunching_optics.py}.
It is archived together with this paper on Zenodo at
\href{https://doi.org/\SupplementDOI}{\texttt{https://doi.org/\SupplementDOI}}.
The verifier uses Python 3.10 or later and only its standard library.
After extraction, run
\begin{center}
\texttt{python verify\_fourier\_bunching\_optics.py}
\end{center}
All comparisons use exact integer or rational arithmetic. It supplies the
finite arithmetic in Section~\ref{sec:one}; the infinite ranges and all
asymptotic results have analytic proofs in the paper.

For completeness, the computation can be reproduced without the program.
Use the integer scaling $z_k=q!h!c_{h,j,k}$ in \eqref{eq:rec}. At $h=0$
the nonzero entries for $j>0$ are
\[
 z_k=q(j-1)!(q-j-1)!\binom qk k.
\]
For $j=0$ the only initial entry is $q!$. At each auxiliary addition,
divide
\[
 (n-d-k)(n+1-k)z_k+k(d+1-k)z_{k-1}
\]
by $n+1-2k$, interpreting absent entries as zero. The verifier checks
exact divisibility at each step. The independent positive sum
\eqref{eq:R2} gives the same last coefficient in every singlet comparison.

For the two-excitation test use the largest available $k\le2$, then
compare the rational $q$th powers in \eqref{eq:joint} for
$5\le q\le15$. The three-excitation improvement uses the integer
inequality displayed after \eqref{eq:two} for $5\le q\le25$.
For every odd $5\le q\le49$, compare the complete lists $J_j,H_j$
defined in \eqref{eq:singlet-lists}, together with 1. No numerical
transmittance is needed. The base of the infinite singlet failure test is
$1250\cdot24^{49}>24\cdot26^{49}$.

Finally, the $q=255$ product comparison uses the rational numbers $a,b,c,u$
defined in that section. The inequalities $0<c$ and
$c^q<u<(q/(q+1))^q$ certify applicability of \eqref{eq:R1} and its
strict lower bound $a$. The inequality
$((q+1)/2)^q u^{127}<b^q$ certifies the singlet upper bound.
Taking positive $q$th roots preserves every comparison.

\section*{Acknowledgments}
The proofs in this paper were developed by OpenAI's GPT models (Sol and Astra)
and Anthropic's Claude Fable models under the author's guidance.
The author takes full responsibility for the contents of this paper.

\end{document}